\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb}
\usepackage[margin=27mm]{geometry}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\ord}{ord}

\title[The cross number conjecture of Gao and Wang]{On the cross number conjecture of Gao and Wang for finite abelian $p$-groups}
\author{Wenkai Yang}
\address{Center for Combinatorics\\
Nankai University\\
Tianjin 300071, P.R. China}
\email{9820250116@nankai.edu.cn}
\subjclass[2020]{Primary 11B75; Secondary 11B30, 11R27, 20K01}

\keywords{Zero-sum sequences, unique factorization, Narkiewicz constant, cross number, finite abelian groups, group algebras, characters}
\date{}

\begin{document}
\begin{abstract}
Let $G$ be a finite abelian group and let $S=(g_1,\cdots,g_l)$ be a sequence of nonzero elements from $G$.
Let
\[
 k(S)=\sum_{i=1}^l\frac{1}{\ord(g_i)}
\]
denote the cross number of $S$.
We call $S$ a \emph{unique factorization zero-sum sequence} if there is only one partition of $[1,l]$ into the index sets of minimal zero-sum subsequences of $S$.
Let $K_1(G)$ denote the maximal cross number of a unique factorization zero-sum sequence over $G\setminus\{0\}$.
In 2012 Gao and Wang introduced this invariant and conjectured a formula for $K_1(G)$.
For elementary $p$-groups their conjecture states that $K_1(C_p^r)=r$.
In this paper we obtain $r\le K_1(C_p^r)<r+r/p$ for every prime $p$ and every positive integer $r$, where the lower bound was proved by Gao and Wang.
We show that the equality $K_1(C_p^r)=r$ follows from a conjecture of Alon, Linial and Meshulam on permanents.
We prove that $K_1(C_p^3)=3$ for every prime $p$, $K_1(C_5^r)=r$ for $1\le r\le15$ and $K_1(C_7^r)=r$ for $1\le r\le9$.
The conjecture of Gao and Wang is also verified for all finite abelian $3$-groups.
For $p=2,3$ and $|G|=p^m$ we determine all the unique factorization zero-sum sequences $S$ over $G\setminus\{0\}$ with $k(S)=K_1(G)$ and show that each of them is a product of $m$ minimal zero-sum sequences of length $p$.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

Let $\mathbb N$ denote the set of positive integers and let $[a,b]=\{x\in\mathbb Z\mid a\le x\le b\}$ for $a,b\in\mathbb R$.
Let $G$ be a finite abelian group with $|G|>1$, and denote the group operation by addition.
Let $S=(g_1,\cdots,g_l)$ be a sequence of elements from $G$ (repetition allowed).
For convenience we denote $S$ by $g_1\cdot\ldots\cdot g_l$, and by $g^l$ if $g_1=\cdots=g_l=g$.
We call $|S|=l$ the length of $S$ and $\sigma(S)=\sum_{i=1}^l g_i$ the sum of $S$.
For every $g\in G$ let $v_g(S)$ denote the number of times that $g$ occurs in $S$.
Let $T=g_{i_1}\cdots g_{i_t}$ be a subsequence of $S$.
We call $I_T=\{i_1,\cdots,i_t\}$ the index set of $T$.
By $ST^{-1}$ we denote the subsequence with index set $[1,l]\setminus I_T$.
We identify two subsequences $T_1$ and $T_2$ of $S$ if and only if $I_{T_1}=I_{T_2}$.

We call $S$ a \emph{zero-sum sequence} if $\sigma(S)=0$, and a \emph{zero-sum free sequence} if $S$ contains no nonempty zero-sum subsequence.
A nonempty zero-sum sequence is called a \emph{minimal zero-sum sequence} if it contains no nonempty proper zero-sum subsequence.
Every zero-sum sequence $S$ over $G\setminus\{0\}$ is a product $S=S_1\cdots S_t$ of minimal zero-sum sequences.
We call $S=S_1\cdots S_t$ an \emph{irreducible factorization} of $S$.
We identify two irreducible factorizations which differ only in the order of the factors.
We say that $S$ is a \emph{unique factorization zero-sum sequence} if $S$ has only one irreducible factorization.

Let $N_1(G)$ denote the maximal length of a unique factorization zero-sum sequence over $G\setminus\{0\}$.
For $G=C_{n_1}\oplus\cdots\oplus C_{n_r}$ with $1<n_1\mid\cdots\mid n_r$, Narkiewicz and \'Sliwa \cite{NS} conjectured in 1982 that $N_1(G)=n_1+\cdots+n_r$.
Wang \cite[Corollary~4.1]{W} disproved this conjecture by showing that for every $r\ge5$ the difference $N_1(G)-(n_1+\cdots+n_r)$ can be arbitrarily large for groups of rank $r$.
For elementary $p$-groups we have the following conjecture \cite[Conjecture~19]{He}.

\begin{conjecture}\label{conj:length}
$N_1(C_p^r)=rp$ holds for every prime $p$ and every $r\in\mathbb N$.
\end{conjecture}

Let $k(S)=\sum_{i=1}^l1/\ord(g_i)$ denote the cross number of $S=g_1\cdot\ldots\cdot g_l$.
In 2012 Gao and Wang \cite{GW} defined
\[
 K_1(G)=\max\{k(S)\mid S\text{ is a unique factorization zero-sum sequence over }G\setminus\{0\}\}.
\]
Let $G=\bigoplus_{i=1}^r\bigoplus_{j=1}^{t_i}C_{p_i^{e_{ij}}}$, where $p_1,\cdots,p_r$ are distinct primes.
Set
\[
 K_1^*(G)=\sum_{i=1}^r\sum_{j=1}^{t_i}\frac{p_i^{e_{ij}}-1}{p_i^{e_{ij}}-p_i^{e_{ij}-1}}
 =\sum_{i=1}^r\sum_{j=1}^{t_i}\sum_{h=0}^{e_{ij}-1}\frac1{p_i^h}.
\]
Gao and Wang \cite[Proposition~3(2) and Conjecture~1]{GW} proved that $K_1(G)\ge K_1^*(G)$ and made the following conjecture.

\begin{conjecture}\label{conj:cross}
$K_1(G)=K_1^*(G)$ holds for every finite abelian group $G$ with $|G|>1$.
\end{conjecture}

For $G=C_p^r$ we have $k(S)=|S|/p$ for every sequence $S$ over $G\setminus\{0\}$, since all nonzero elements of $G$ have order $p$.
Thus $K_1(G)=N_1(G)/p$ and $K_1^*(G)=r$, and Conjectures~\ref{conj:length} and~\ref{conj:cross} are equivalent for $G=C_p^r$.
For general $G$ the orders may differ, so Wang's counterexamples do not by themselves disprove Conjecture~\ref{conj:cross}.

Conjecture~\ref{conj:length} holds for $p=2,3$ or $r=1,2$ \cite[Lemma~3.7]{GHL}.
Gao, Hui, Li, Li, Qu and Zhong \cite[Theorem~3.14]{GHL} verified it for $p=5$ and $r\le9$, for $p=7$ and $r\le6$, for $p=11$ and $r\le4$, and for $p=13,17,19,23$ and $r\le3$.
We shall prove the following result.

\begin{theorem}\label{thm:elementary}
Let $p$ be a prime and let $r$ be a positive integer.
Then $N_1(C_p^r)=rp$ and $K_1(C_p^r)=r$ if one of the following holds.
\begin{enumerate}
\item $r\le3$.
\item $p=5$ and $r\le15$.
\item $p=7$ and $r\le9$.
\item $p=11$ and $r\le6$.
\item $p=13$ and $r\le5$.
\item $17\le p\le23$ and $r\le4$.
\end{enumerate}
\end{theorem}

Let $p$ be a prime and let $n\in\mathbb N$.
In Proposition~\ref{prop:three} we shall show that if the conjecture of Alon, Linial and Meshulam on permanents \cite[Conjecture~4.3]{ALM} holds for all choices of $p$ nonsingular $n\times n$ matrices over $\mathbb F_p$, then $N_1(C_p^r)=rp$ and hence $K_1(C_p^r)=r$ for every $r\in[1,n]$.
For $n=3$ the hypothesis of Proposition~\ref{prop:three} follows from a result of Jafari \cite[Theorem~A]{J} on the union of $p$ bases.
This proves Theorem~\ref{thm:elementary} for $r\le3$.

For odd $p$ it follows from \cite[Lemma~2 and Proposition~1]{G97} that $K_1(C_p^r)/r-1\le(\log_3 p-1)/p$.
For every prime $p$ and every $r\in\mathbb N$ we obtain
\[
 rp\le N_1(C_p^r)<(p+1)r,\qquad r\le K_1(C_p^r)<r+\frac rp.
\]
Thus $K_1(C_p^r)/r=1+O(1/p)$ as $p\to\infty$, uniformly in $r$.
For odd $p$ we prove a sharper upper bound in Theorem~\ref{thm:uniform}.

Gao and Wang \cite[Theorem~2]{GW} determined $K_1(G)$ for cyclic $p$-groups and for elementary $2$-groups and $3$-groups.
This together with \cite[Theorem~6(1)]{Kriz} implies $K_1(G)=K_1^*(G)$ for $G=C_{p^m}\oplus C_p^s$ with $p=2,3$ and $m,s\in\mathbb N$.
Let $k(G)$ denote the maximal cross number of a zero-sum free sequence over $G$.
If $G$ is a $2$-group, then by an inequality due to Girard \cite[Proposition~42]{Kriz} we have $K_1(G)\le2k(G)$.
Since $2k(G)=K_1^*(G)$ for $2$-groups by \cite{Ger} (see also \cite{Kriz}), we obtain $K_1(G)=K_1^*(G)$.

Kriz \cite[Section~9]{Kriz} proposed to study the structure of the unique factorization zero-sum sequences $S$ with $k(S)=K_1(G)$.
We solve this problem for $2$-groups and $3$-groups and verify Conjecture~\ref{conj:cross} for all $3$-groups.
For $G=C_{p^{a_1}}\oplus\cdots\oplus C_{p^{a_r}}$ with $p$ a prime and $a_i\in\mathbb N$, let $a=\max_i a_i$ and set
\[
 H_j=\{g\in G\mid p^jg=0\}\quad(0\le j\le a),\qquad
 r_j=|\{i\in[1,r]\mid a_i\ge j\}|\quad(1\le j\le a).
\]

\begin{theorem}\label{thm:small}
Let $p=2$ or $3$ and let $G=C_{p^{a_1}}\oplus\cdots\oplus C_{p^{a_r}}$.
Then $K_1(G)=K_1^*(G)$.
Let $S=S_1\cdots S_l$ be an irreducible factorization of a zero-sum sequence $S$ over $G\setminus\{0\}$.
Then $S$ has a unique factorization and $k(S)=K_1(G)$ if and only if the following conditions hold.
\begin{enumerate}
\item For every $i\in[1,l]$, $|S_i|=p$ and all the elements of $S_i$ have the same order.
\item For every $j\in[1,a]$ there are exactly $r_j$ factors consisting of elements of order $p^j$.
For any choice of $g_1,\cdots,g_{r_j}$, one from each of these factors, $g_1+H_{j-1},\cdots,g_{r_j}+H_{j-1}$ form a basis of $H_j/H_{j-1}$.
\end{enumerate}
In particular, $|S|=p(a_1+\cdots+a_r)$ for every such $S$.
\end{theorem}

In Section~\ref{sec:odd} we prove Theorem~\ref{thm:uniform} and estimate the number of factors of odd length.
These estimates are used in Section~\ref{sec:weights} to prove Theorem~\ref{thm:elementary} and to obtain a further upper bound for $N_1(C_p^r)$ when $p\ge5$ (Theorem~\ref{thm:bound}).
In Section~\ref{sec:groups} we prove Theorem~\ref{thm:small}.
For odd $p$ we determine all unique factorization zero-sum sequences $S$ over a $p$-group $G$ with $k(S)=K_1^*(G)$ and $|S_i|\ge p$ for each factor $S_i$ of odd length (Proposition~\ref{prop:structure}).
By Corollary~\ref{cor:extension}, Conjecture~\ref{conj:cross} holds for $C_{p^m}\oplus C_p^{r-1}$ and $C_{q^m}\oplus C_p^r$ with $(p,r)$ as in Theorem~\ref{thm:elementary}, $m\in\mathbb N$ and $q$ a prime different from $p$.
For every prime $p\ge5$ we construct a minimal zero-sum sequence over $C_p^3$ for which the splitting proposed by He \cite[Section~5]{He} fails for every index (Theorem~\ref{thm:allpositions}).
In Section~\ref{sec:eta} we determine the maximal weight of a holomorphic eta quotient of prime power level whose associated sequence has a unique factorization (Proposition~\ref{prop:eta}).

\section{On the Number of Factors of Odd Length}\label{sec:odd}

We denote the empty sequence by $1$ and use $T\mid S$ to mean that $T$ is a subsequence of $S$.
In a product over $g\mid S$ every element of $S$ is counted with its multiplicity.
Let $\Sigma_0(S)=\{\sigma(T):T\mid S\}$.

Let $S=S_1\cdots S_l$ be an irreducible factorization of $S$ over $G\setminus\{0\}$.
Then $S$ has a unique factorization if and only if every zero-sum subsequence of $S$ is a product of some of the $S_i$.
Indeed, any irreducible factorization of a zero-sum subsequence $T$ extends to one of $S$ by factoring $ST^{-1}$.
Conversely, the condition implies that every minimal zero-sum subsequence is one of the $S_i$.

Let $p$ be a prime and let $G=\langle e_1\rangle\oplus\cdots\oplus\langle e_r\rangle$ with $\ord(e_i)=p^{a_i}$ for every $i\in[1,r]$.
The group algebra $\mathbb F_p[G]$ has basis $(X^g)_{g\in G}$ with $X^gX^h=X^{g+h}$ and $X^0=1$.
For $A=\sum_{g\in G}a_gX^g\in\mathbb F_p[G]$ let $[X^0]A=a_0$.
Let $Y_i=1-X^{e_i}$.
Since $Y_i^{p^{a_i}}=1-X^{p^{a_i}e_i}=0$ and $X^{e_i}=1-Y_i$, the monomials $\prod_{i=1}^r Y_i^{b_i}$ with $0\le b_i<p^{a_i}$ span $\mathbb F_p[G]$.
Their number is $|G|$, so they form a basis.
For a sequence $T$ over $G\setminus\{0\}$ let $P(T)=\prod_{g\mid T}(1-X^g)$.
On expanding the product we obtain
\begin{equation}\label{eq:trace}
[X^0]X^yP(T)=\sum_{\substack{V\mid T\\ \sigma(V)=-y}}(-1)^{|V|}\quad\text{for every }y\in G.
\end{equation}

\begin{lemma}\label{lem:poly}
Let $G=C_p^r$ and let $T$ be a sequence over $G\setminus\{0\}$.
Let $d=r(p-1)$.
If $|T|>d$, then $P(T)=0$.
If $|T|\le d$, then $[X^0]X^yP(T)$ is a polynomial function of $y$ of total degree at most $d-|T|$.
\end{lemma}
\begin{proof}
Since each $1-X^g$ has zero constant term in the $Y_i$ and all monomials of degree greater than $d$ vanish, $P(T)=0$ for $|T|>d$.
Let $|T|\le d$ and $y=\sum_{i=1}^r y_i e_i$ with $0\le y_i<p$.
In $X^y=\prod_{i=1}^r\sum_{j=0}^{p-1}(-1)^j\binom{y_i}{j}Y_i^j$ only monomials of degree at most $d-|T|$ can have a nonzero product with $P(T)$.
Since $\binom{y_i}{j}$ has degree $j$ in $y_i$ for $j<p$, the result follows.
\end{proof}

Let now $p$ be an odd prime and let $S$ be a unique factorization zero-sum sequence over $G\setminus\{0\}$, where $G=C_p^r$.
Let $S=S_1\cdots S_l$ be the irreducible factorization of $S$, where $|S_i|$ is odd if and only if $i\in[1,q]$.
We call $S_1,\cdots,S_q$ the odd factors of $S$.
Since $|S_i|\ge3$ for $i\in[1,q]$, we may choose $x_i,b_i$ in $S_i$ with different indices.
Let $T=S(x_1\cdots x_q)^{-1}$ and $s=r(p-1)-|T|=r(p-1)-|S|+q$.

\begin{lemma}\label{lem:interpolate}
We have $s\ge0$.
For every $I\subseteq[1,q]$ there exists a polynomial $f_I$ on $G$ of total degree at most $s+|I|$ such that
\begin{equation}\label{eq:cube}
 f_I\Big(\sum_{j=1}^q t_jx_j+\sum_{i\in I}u_i b_i\Big)
 =\prod_{i\in I}(1-t_i-u_i)\qquad(t_j,u_i\in\{0,1\}).
\end{equation}
\end{lemma}
\begin{proof}
Let $T_I=T(\prod_{i\in I}b_i)^{-1}$ and $f_I(y)=2^{q-l}[X^0]X^yP(T_I)$.
By \eqref{eq:trace} we have to consider all $V\mid T_I$ such that $V\prod_{j=1}^q x_j^{t_j}\prod_{i\in I}b_i^{u_i}$ is zero-sum.
If $t_i\ne u_i$ for some $i\in I$, then this sequence contains exactly one of $x_i$ and $b_i$ at the two prescribed indices of $S_i$.
By uniqueness there is no such $V$ and both sides of \eqref{eq:cube} are zero.
So we may assume that $t_i=u_i$ for all $i\in I$.
Then by uniqueness the required subsequences are precisely
\[
 V=\prod_{\substack{j\in[1,q]\setminus I\\t_j=1}}(S_jx_j^{-1})
   \prod_{\substack{i\in I\\t_i=1}}\big(S_i(x_ib_i)^{-1}\big)
   \prod_{k\in J}S_k,\qquad J\subseteq[q+1,l].
\]
Since $|S_j|-1$ is even for $j\in[1,q]$ and $|S_i|-2$ is odd for $i\in I$, we have $(-1)^{|V|}=\prod_{i\in I}(1-t_i-u_i)$.
There are $2^{l-q}$ choices of $J$, whence \eqref{eq:cube} follows.
In particular $f_\varnothing(0)=1$, whence $|T|\le r(p-1)$ by Lemma~\ref{lem:poly}.
Thus $s\ge0$ and $\deg f_I\le r(p-1)-|T_I|=s+|I|$ by the same lemma.
\end{proof}

We first obtain an upper bound independent of the number of odd factors.

\begin{theorem}\label{thm:uniform}
Let $p$ be an odd prime, $r\in\mathbb N$ and $\alpha=(1+\sqrt5)/2$.
Then
\[
 N_1(C_p^r)\le r\big(p+1+\log_\alpha(1-\alpha^{-p})\big)<(p+1)r.
\]
\end{theorem}
\begin{proof}
For $I\subseteq[1,q]$ let $f_I$ be as in Lemma~\ref{lem:interpolate}.
Letting all $u_i=0$ in \eqref{eq:cube}, we obtain
\[
 f_I\Big(\sum_{j=1}^q t_jx_j\Big)=\prod_{i\in I}(1-t_i)\qquad(t_j\in\{0,1\}).
\]
The $2^q$ functions on the right are linearly independent over $\mathbb F_p$.
Indeed, for $J\subseteq[1,q]$, letting $t_j=0$ for $j\in J$ and $t_j=1$ otherwise, the product is $1$ if $I\subseteq J$ and $0$ otherwise.
Thus the matrix of these values is triangular with diagonal entries $1$ when the subsets are arranged in order of increasing cardinality.
Consequently the $f_I$ are linearly independent.

Since $x^p=x$ for every $x\in\mathbb F_p$, we have $f_I=\sum_M a_{I,M}M$, where $M$ runs over all monomials in $r$ variables with each exponent less than $p$ and $a_{I,M}=0$ for $\deg M>s+|I|$.
By the linear independence of the $f_I$, the matrix $(a_{I,M})$ has a nonzero minor of order $2^q$.
Expanding this minor we obtain distinct monomials $M_I$ such that $\prod_I a_{I,M_I}\ne0$.
Thus $\deg M_I\le s+|I|$ for every $I\subseteq[1,q]$.
It follows that for $0<z<1$,
\[
 z^s(1+z)^q=\sum_I z^{s+|I|}\le\sum_I z^{\deg M_I}
 \le\sum_M z^{\deg M}=(1+z+\cdots+z^{p-1})^r.
\]
Let $z=\alpha^{-1}$.
Since $1+z=\alpha$, $1-z=\alpha^{-2}$ and $q-s=|S|-r(p-1)$, we obtain $\alpha^{|S|-r(p-1)}\le\alpha^{2r}(1-\alpha^{-p})^r$.
Taking logarithms to base $\alpha$ we obtain the assertion.
\end{proof}

For odd $p$ we have $|S|\le r(p-1)+q$ by Gao \cite[Proposition~1]{G97} and $3^q\le\prod_{i=1}^l|S_i|\le p^r$ by \cite[Lemma~2]{G97} (see also \eqref{eq:product}).
This implies that $N_1(C_p^r)\le r(p-1+\log_3 p)$.
For $p\ge11$ the upper bound in Theorem~\ref{thm:uniform} is smaller since $\log_3 p>2$.
Since $K_1(C_p^r)=N_1(C_p^r)/p\ge r$, it follows from Theorem~\ref{thm:uniform} that for every odd prime $p$,
\[
 0\le\sup_{r\ge1}\left(\frac{K_1(C_p^r)}r-1\right)
 \le\frac{1+\log_\alpha(1-\alpha^{-p})}{p}<\frac1p.
\]
For $p=2$ the supremum is zero since $N_1(C_2^r)=2r$.
Thus the upper bound for $K_1(C_p^r)/r-1$ is reduced from $(\log_3 p-1)/p$ to $O(1/p)$ as $p\to\infty$, uniformly in $r$.

For a further estimate of $q$ we need the following lemma.

\begin{lemma}\label{lem:difference}
Let $J$ be a nonempty finite set and let $H=\langle v_j:j\in J\rangle$, where $v_j\in G\setminus\{0\}$ for every $j\in J$.
Let $d\in\mathbb N$ and suppose that $\langle v_j:j\in J\setminus I\rangle=H$ for every $I\subseteq J$ with $|I|<d$.
If a polynomial $f$ on $H$ of degree at most $d$ satisfies
\[
 f\Big(\sum_{j\in J}t_jv_j\Big)=b+\sum_{j\in J}c_jt_j\qquad(t_j\in\{0,1\})
\]
for some $b,c_j\in\mathbb F_p$, then $f-f(0)$ is linear on $H$.
\end{lemma}
\begin{proof}
We proceed by induction on $d$.
The assertion is clear for $d=1$.
Let now $d\ge2$ and let $i\in J$.
For $J'=J\setminus\{i\}$ we have $\langle v_j:j\in J'\rangle=H$.
Moreover, if $I\subseteq J'$ and $|I|<d-1$, then $|I\cup\{i\}|<d$, whence $\langle v_j:j\in J'\setminus I\rangle=H$.
The polynomial $f(y+v_i)-f(y)$ has degree at most $d-1$ and equals $c_i$ for $y=\sum_{j\in J'}t_jv_j$ with $t_j\in\{0,1\}$.
By the induction hypothesis this difference is affine linear on $H$ and hence is constant, since these sums include $0$ and a basis of $H$.
Thus $f(y+v_i)-f(y)=c_i$ for all $i\in J$ and $y\in H$.
Every $z\in H$ is a sum of the $v_i$ with repetitions allowed.
Adding the differences along such a sum, first starting at $y$ and then at $0$, we obtain $f(y+z)-f(y)=f(z)-f(0)$.
Therefore, $f-f(0)$ is linear on $H$.
\end{proof}

For $J\subseteq[1,q]$ let $H_J=\langle x_j:j\in J\rangle$, where $H_\varnothing=\{0\}$.
For $J\ne\varnothing$ let $m(J)=\min\{|I|:I\subseteq J,\ H_{J\setminus I}\ne H_J\}$.
The following theorem strengthens Gao's estimate $|S|\le r(p-1)+q$.

\begin{theorem}\label{thm:relations}
Let $J_1,\cdots,J_k$ be pairwise disjoint subsets of $[1,q]$ such that $(x_j)_{j\in J_i}$ is linearly dependent for each $i\in[1,k]$.
Then
\[
 |S|\le r(p-1)+q-\sum_{i=1}^k 2\left\lceil\frac{m(J_i)}2\right\rceil
 \le r(p-1)+q-2k.
\]
\end{theorem}
\begin{proof}
For $i\in[1,k]$ let $h_i=2\lceil m(J_i)/2\rceil$, $y_i=\sum_{j\in J_i}t_jx_j$ and $w_i=\sum_{j\in J_i}x_j$.
By linear dependence there exists $a_i\in J_i$ such that $x_{a_i}\in H_{J_i\setminus\{a_i\}}$.
Suppose that $1-t_{a_i}=f(y_i)$ on $\{0,1\}^{J_i}$ for a polynomial of degree at most $h_i$.
Since $w_i-y_i=\sum_{j\in J_i}(1-t_j)x_j$, we have $f(w_i-y_i)=t_{a_i}$.
Let $g(y)=(1+f(y)-f(w_i-y))/2$.
Then $g(y_i)=1-t_{a_i}$ and, since $h_i$ is even, the terms of degree $h_i$ cancel.
Thus $\deg g\le h_i-1\le m(J_i)$.
By Lemma~\ref{lem:difference} with $J=J_i$, $v_j=x_j$ and $d=m(J_i)$, $g-g(0)$ is linear on $H_{J_i}$.
But $g(x_j)-g(0)=0$ for every $j\in J_i\setminus\{a_i\}$ and $g(x_{a_i})-g(0)=-1$, a contradiction.

Thus on the space of functions from $\{0,1\}^{J_i}$ to $\mathbb F_p$ there is a linear functional $\lambda_i$ which vanishes on all polynomials in $y_i$ of degree at most $h_i$ and satisfies $\lambda_i(1-t_{a_i})=1$.
Indeed, a basis of this subspace together with $1-t_{a_i}$ extends to a basis of the whole space.
In \eqref{eq:cube} let $I=\{a_1,\cdots,a_k\}$, all $u_i=0$ and $t_j=0$ for $j\notin\bigcup_{i=1}^k J_i$.
Applying the $\lambda_i$ successively to the disjoint sets of variables we obtain $1$ on the right.
Every monomial of $f_I(y_1+\cdots+y_k)$ of degree less than $\sum_{i=1}^k(h_i+1)$ has degree at most $h_i$ in some $y_i$ and contributes zero.
Therefore, $s+k\ge\sum_{i=1}^k(h_i+1)$ by Lemma~\ref{lem:interpolate}, proving the theorem.
\end{proof}

The following estimate for $q$ was proved for $r\ge2$ by Gao et al.~\cite[Lemma~3.13]{GHL}.
If $|S|=rp+t$ with $t\ge1$, then by Lemma~\ref{lem:interpolate} we have $q\ge r+t>r$.
Therefore, $x_1,\cdots,x_q$ are linearly dependent and it follows from Theorem~\ref{thm:relations} with $k=1$ that
\begin{equation}\label{eq:odd}
q\ge r+t+2.
\end{equation}
More generally, $|S|\le rp$ whenever the sum in Theorem~\ref{thm:relations} is at least $q-r$.
For example, if $|S|=rp+1$ and $q=r+3$, there are no disjoint $J_1,J_2\subseteq[1,q]$ such that both $(x_j)_{j\in J_1}$ and $(x_j)_{j\in J_2}$ are linearly dependent.

For the remainder of this section let $p\ge5$.
If $|S|=rp+t$ with $t\ge1$, then $s=q-r-t\ge2$ by \eqref{eq:odd} and $s$ is even since $|S|\equiv q\pmod2$.
We shall consider the case $s=2$.

For $v_1,\cdots,v_n\in G$ let
\[
 V=\{(z_1,\cdots,z_n)\in\mathbb F_p^n:\ \textstyle\sum_{j=1}^n z_jv_j=0\},
 \qquad \lambda_j(z)=z_j\quad(z\in V).
\]
Clearly $\lambda_1,\cdots,\lambda_n$ span $V^*$.

\begin{lemma}\label{lem:cubic}
Suppose that a polynomial $f$ on $G$ of degree at most three satisfies
\[
 f\Big(\sum_{j=1}^n t_jv_j\Big)=b_0+\sum_{j=1}^n b_jt_j
 \qquad(t_1,\cdots,t_n\in\{0,1\}).
\]
Then $\sum_{j=1}^n b_j\lambda_j$ belongs to the span of those $\lambda_i\ne0$ for which $\langle\lambda_i\rangle=\langle\lambda_j\rangle$ for some $j\ne i$ with $\lambda_j\ne0$.
\end{lemma}
\begin{proof}
Let $z\in V$ be such that $z_i=0$ whenever $\langle\lambda_i\rangle=\langle\lambda_j\rangle$ for some $j\ne i$.
It suffices to show that $\sum_{i=1}^n b_iz_i=0$, since the linear forms vanishing on the common kernel of a family of linear forms belong to their span.
Let $J=\{j\in[1,n]:v_j\ne0,\ \lambda_j\ne0\}$ and let $H=\langle v_j:j\in J\rangle$.
Since $v_j=0$ implies $b_j=0$, we have $\sum_{j\in J}b_jz_j=\sum_{j=1}^n b_jz_j$.

For $i\in J$ with $z_i\ne0$ we assert that $f(y+v_i)-f(y)=b_i$ for all $y\in H$.
Indeed, $\sum_{j\in J}z_jv_j=0$ implies $\langle v_j:j\in J\setminus\{i\}\rangle=H$.
For every $j\in J\setminus\{i\}$ we have $\langle\lambda_j\rangle\ne\langle\lambda_i\rangle$, whence there exists $w\in\ker\lambda_i$ with $w_j\ne0$.
Since $\sum_{h\in J}w_hv_h=0$, we obtain $\langle v_h:h\in J\setminus\{i,j\}\rangle=H$.
Now $f(y+v_i)-f(y)$ has degree at most two and equals $b_i$ at all the subsequence sums of $\prod_{j\in J\setminus\{i\}}v_j$.
By Lemma~\ref{lem:difference} with $J\setminus\{i\}$ in place of $J$ and $d=2$, the difference is affine linear on $H$ and hence constant since the sums include $0$ and a basis of $H$.

Representing each $z_i$ by an integer in $[0,p-1]$ and adding the differences along the partial sums of $\prod_{i\in J}v_i^{z_i}$, we obtain
\[
 \sum_{i\in J}b_iz_i=f\Big(\sum_{i\in J}z_iv_i\Big)-f(0)=0.
\]
This proves the lemma.
\end{proof}

\begin{lemma}\label{lem:coloop}
Suppose that $s=2$ and $\langle x_1,\cdots,x_q\rangle=G$.
Then there exists $i\in[1,q]$ such that $x_i\notin\langle x_j:j\ne i\rangle$.
\end{lemma}
\begin{proof}
Assume to the contrary that $m([1,q])\ge2$.
By Lemma~\ref{lem:interpolate}, $f_\varnothing(y)=2^{q-l}[X^0]X^yP(T)$ has degree at most two and equals $1$ at all the subsequence sums of $x_1\cdots x_q$.
Since $m([1,q])\ge2$, by Lemma~\ref{lem:difference} with $v_j=x_j$ and $d=2$ we obtain that $f_\varnothing$ is affine linear on $G$.
Thus $f_\varnothing=1$ on $G$ since the $x_j$ span $G$.
Therefore, $P(T)=2^{l-q}\sum_{u\in G}X^u$.
Since doubling and translation permute $G$, we have
\[
 P(T)=\prod_{g\mid T}(1-X^{2g})
     =P(T)\prod_{g\mid T}(1+X^g)=2^{|T|}P(T).
\]
Since $[X^0]P(T)=2^{l-q}\ne0$ and $|T|=r(p-1)-2$, we obtain $1=2^{|T|}=4^{-1}$ in $\mathbb F_p$.
This contradicts $p\ge5$.
\end{proof}

For $s=2$ and $|I|=2$ the polynomial in Lemma~\ref{lem:interpolate} has degree at most four.
We need the following observation concerning such polynomials.

\begin{lemma}\label{lem:quartic}
Let $V$ and $\lambda_1,\cdots,\lambda_n$ be as in Lemma~\ref{lem:cubic}.
Let $Q$ be a homogeneous quadratic polynomial in $n$ variables.
Suppose that for some polynomial $f$ on $G$ of degree at most four and some $b\in\mathbb F_p$ we have
\[
 f\Big(\sum_{i=1}^n y_iv_i\Big)=b+Q(y)\qquad(y\in\{-1,1\}^n).
\]
Then the restriction of $Q$ to $V$ belongs to the span of $\lambda_1^2,\cdots,\lambda_n^2$.
\end{lemma}
\begin{proof}
Replacing $f(x)$ by $(f(x)+f(-x))/2$, we may assume that the left-hand side is $a+L(y)+P(y)$, where $L$ and $P$ are homogeneous of degrees two and four in the entries of $\sum_i y_iv_i$.
Let $\partial_i$ denote differentiation with respect to $y_i$ and let
\[
 B(y)=\sum_{i=1}^n\left(\frac12\partial_i^2P(y)-\frac13y_i\partial_i^3P(y)\right).
\]
Since $P$ is homogeneous of degree four in the entries of $\sum_i y_iv_i$, every derivative of $P$ of order less than four vanishes on $V$.
Thus $L$ and $B$ both vanish on $V$.

On substituting $y_i^2=1$ for every $i$, the terms of degree two in $P$ come from $y_i^2y_jy_k$ with $i,j,k$ distinct and from $y_i^3y_j$ with $i\ne j$.
In the formula for $B$, the monomial $y_i^2y_jy_k$ contributes $y_jy_k$ and $y_i^3y_j$ contributes $3y_iy_j-2y_iy_j=y_iy_j$.
All other monomials of degree four contribute zero or a linear combination of squares.
Since the squarefree monomials are linearly independent on $\{-1,1\}^n$ by successive evaluation at the two signs, $Q-L-B$ is a linear combination of $y_1^2,\cdots,y_n^2$.
Restricting to $V$ we obtain the assertion.
\end{proof}

\begin{proposition}\label{prop:low}
Let $p\ge5$, $r\le9$ and $|S|=rp+t$ with $t\ge1$.
Then $q\ge r+t+4$ unless $r\in\{8,9\}$, $t=1$ and at least six odd factors have length greater than three.
\end{proposition}
\begin{proof}
Since $s\ge2$ is even, it suffices to consider $s=2$, whence $q=r+t+2$.
Let $V$ and $\lambda_1,\cdots,\lambda_q$ be as in Lemma~\ref{lem:cubic} with $v_j=x_j$ for every $j\in[1,q]$.
We first show that $\dim V=3$, $t=1$ and $q=r+3$.
Let $k=\dim V=q-\dim\langle x_1,\cdots,x_q\rangle\ge t+2$.
We assert that the $\lambda_j^2$ span all quadratic forms on $V$.
In \eqref{eq:cube} let $I=\{i,j\}$ with $i\ne j$ and $u_i=u_j=0$.
Substituting $t_h=(1+y_h)/2$ and adding the equalities for $y$ and $-y$, we obtain $(1+y_iy_j)/2$ on the right.
The left-hand side is a polynomial of degree at most four in the entries of $\sum_h y_hx_h$.
By Lemma~\ref{lem:quartic}, $\lambda_i\lambda_j$ belongs to the span of the $\lambda_h^2$.
Since the $\lambda_h$ span $V^*$, the assertion follows.

Let $c$ be the number of zero functionals among the $\lambda_j$.
Two indices $i,j$ with $\lambda_i,\lambda_j\ne0$ belong to the same class if and only if $\langle\lambda_i\rangle=\langle\lambda_j\rangle$.
Let $a$ be the number of classes and $b$ the number of classes containing at least two indices.
Since proportional forms have proportional squares and the space of quadratic forms on $V$ has dimension $k(k+1)/2$, we have $a\ge k(k+1)/2$.
By \eqref{eq:cube} with $I=\{i\}$ and $u_i=0$, Lemma~\ref{lem:cubic} implies that the functionals in the $b$ classes span $V^*$.
Thus $b\ge k$ and
\[
 9+k\ge r+k\ge q\ge c+a+b\ge c+k(k+1)/2+k.
\]
Since $k\ge t+2\ge3$, we obtain $k=3$, $t=1$ and $q=r+3\le12$.
Consequently $x_1,\cdots,x_q$ span $G$.
Since $\lambda_j=0$ if and only if $x_j\notin\langle x_h:h\ne j\rangle$, it follows from Lemma~\ref{lem:coloop} that $c\ge1$.
These conclusions hold for every choice of the $x_j$.

We now show that there are at least three classes of size two.
Among all choices of $x_1,\cdots,x_q$ let $c$ be maximal.
Thus on replacing any $x_i$ by another element of $S_i$ the number of zero coordinate forms in the new space of relations is at most $c$.
The sum of $|J|-1$ over all classes $J$ is $q-c-a\le5$.
Since $b\ge3$, some class has size two.
Let $\{i,i'\}$ be any class of size two, where either index may be denoted by $i$.
There is a linear form $\theta$ on $G$ with $\theta(x_i)=1$, $\theta(x_{i'})\ne0$ and $\theta(x_h)=0$ for $h\notin\{i,i'\}$.
Indeed, if $\lambda_{i'}=a'\lambda_i$, then $z\mapsto z_i-z_{i'}/a'$ vanishes on $V$ and hence factors through $z\mapsto\sum_h z_hx_h$.
Since $\theta(x_i)=1$ and $\sigma(S_i)=0$, we have $\theta(\sigma(S_ix_i^{-1}))=-1$.
Hence there is an element $u\mid S_ix_i^{-1}$ with $\theta(u)\ne0$.

Let $W$ be the space of relations among $x_1,\cdots,x_q,u$ and let $\mu_1,\cdots,\mu_q,\nu$ be the corresponding coordinate forms.
Since $x_1,\cdots,x_q$ span $G$, $\dim W=4$ and $\nu\ne0$.
We identify $V$ with $\ker\nu$ by adjoining a last entry zero.
Then $\mu_h|_V=\lambda_h$ for $h\in[1,q]$, and applying $\theta$ to the relations in $W$ we obtain
\begin{equation}\label{eq:pair}
 \mu_i+\theta(x_{i'})\mu_{i'}+\theta(u)\nu=0.
\end{equation}

Let $E=\langle\mu_i,\nu\rangle$.
Since $\mu_i|_V=\lambda_i\ne0$ and $\theta(u)\ne0$, it follows from \eqref{eq:pair} that $\dim E=2$ and $\mu_i,\mu_{i'},\nu$ are pairwise nonproportional forms in $E$.
For $h\ne i,i'$ we have $\mu_h\in E$ if and only if $\lambda_h=0$.
Indeed, every form in $E$ restricts to a multiple of $\lambda_i$ on $V$, and every form vanishing on $V$ is a multiple of $\nu$.

Let $D$ be the span of all $\mu_h\notin E$ such that $\langle\mu_h\rangle=\langle\mu_j\rangle$ for some $j\ne h$.
Of the one-dimensional subspaces of $E$ only $\langle\nu\rangle$ can contain two nonzero coordinate forms.
By Lemma~\ref{lem:cubic} applied to \eqref{eq:cube} with $I=\{i\}$ and $b_i=u$ we have $\mu_i+\nu\in D+\langle\nu\rangle$.
Restricting to $V$ we obtain $\lambda_i\in D|_V$.
Each of the generators $\mu_h$ of $D$ restricts to a nonzero form in one of the other $b-1$ classes of size at least two.
Thus $\dim D\ge2$ since none of these restrictions is proportional to $\lambda_i$.
Since $\lambda_i\in D|_V$ and $\lambda_{i'}$ is a multiple of $\lambda_i$, the forms in the other $b-1$ classes span $V^*$.
Therefore, $b-1\ge3$ and $q\ge1+6+4=11$, whence $r\in\{8,9\}$.
Since $q-c-a\le5$ and $b\ge4$, at most one of the $b$ classes has more than two indices.
Thus at least three classes have size two.

Finally we show that $|S_i|>3$ for either index $i$ of any class $\{i,i'\}$ of size two.
Let $u,W,E$ and $D$ be as above for this choice of $i$.
Assume to the contrary that $S_i=x_iuv$.
We assert that the space $B=\langle\mu_1^2,\cdots,\mu_q^2,\mu_i\nu,\nu^2\rangle$ has dimension ten.
Let $j\ne i$ and let $I=\{i,j\}$, $b_i=u$ and $u_j=0$ in \eqref{eq:cube}.
Substituting $t_h=(1+y_h)/2$ and $u_i=(1+y_{q+1})/2$ and adding the equalities for $y$ and $-y$, we obtain $(y_i+y_{q+1})y_j/2$ on the right.
By Lemma~\ref{lem:quartic} we obtain $(\mu_i+\nu)\mu_j\in B$.

Since $v=-x_i-u$, we have $\alpha x_i+\beta u=(\alpha-\beta)x_i-\beta v$ for all $\alpha,\beta\in\mathbb F_p$.
Thus on replacing $u$ by $v$ we identify the two spaces of relations by the change $(\alpha,\beta)\mapsto(\alpha-\beta,-\beta)$ at the indices of $x_i,u$.
The corresponding coordinate forms are $\mu_i-\nu,-\nu$, and all other forms are unchanged.
Since $(\mu_i-\nu)^2,\nu^2\in B$, it follows from Lemma~\ref{lem:quartic} with $b_i=v$ that $(\mu_i-2\nu)\mu_j\in B$.
Subtracting we obtain $3\nu\mu_j\in B$ for every $j\ne i$.
Since $p\ge5$ and $\nu\mu_i,\nu^2\in B$, it follows that $\nu W^*\subseteq B$.

The quadratic forms vanishing on $V=\ker\nu$ are precisely the products $\nu\lambda$ with $\lambda\in W^*$, as is seen by extending $\nu$ to a basis of $W^*$.
Since the $\mu_h^2$ restrict to the $\lambda_h^2$ which span all quadratic forms on $V$, we obtain $\dim B=4+6=10$.

We next count the one-dimensional subspaces represented by the $\mu_h\notin E$.
The products of two forms in $E$ span a space of dimension three containing $\mu_i\nu$, $\nu^2$ and all $\mu_h^2$ with $\mu_h\in E$.
Since proportional forms have proportional squares, the $q-c-2$ forms $\mu_h\notin E$ represent at least $10-3=7$ distinct one-dimensional subspaces.
Those represented at least twice span $D$, so there are at least $\dim D$ of them.
Therefore, $9\le7+\dim D\le q-c-2\le9$.
It follows that $q=12$, $c=1$ and $\dim D=2$, and exactly two of the seven subspaces are represented twice.

Let $h$ be the unique index with $\lambda_h=0$, so that $\mu_h$ is a multiple of $\nu$.
We shall show that $\mu_h=0$ on $W$.
On replacing $x_i$ by $u$ the space of relations is identified with $\ker\mu_i$ in $W$ by inserting a zero at the index of $x_i$.
All the forms not in $E$ are nonzero on this space, and so are $\nu$ and $\mu_{i'}$ by \eqref{eq:pair}.
The new representatives span $G$ as proved above, so by Lemma~\ref{lem:coloop} one of the corresponding coordinate forms is zero.
Thus $\mu_h$ vanishes on $\ker\mu_i$.
Since $\nu$ does not vanish on $\ker\mu_i$, we obtain $\mu_h=0$ on $W$.

On replacing $x_i$ by $v$ instead, the space of relations is identified with $\ker(\mu_i-\nu)$ in $W$.
If $\mu_{i'}$ vanishes on this space, then both $\mu_h$ and $\mu_{i'}$ vanish on it, contrary to the maximality of $c=1$.
Thus $\mu_{i'}$ is proportional to neither $\mu_i$ nor $\mu_i-\nu$.
For $x_1,\cdots,x_q,u$ the only nonzero coordinate forms in $E$ are $\mu_i,\mu_{i'},\nu$, and for $x_1,\cdots,x_q,v$ they are $\mu_i-\nu,\mu_{i'},-\nu$.
In either case they are pairwise nonproportional.
Thus in both cases the nonzero forms represented at least twice up to a scalar span precisely $D$.
By Lemma~\ref{lem:cubic} applied to \eqref{eq:cube} with $I=\{i\}$ and $b_i=u$ or $v$, we obtain $\mu_i+\nu,\mu_i-2\nu\in D$.
Since $p\ge5$, the two forms span $E$, whence $D=E$ by $\dim D=2$.
But $D$ is spanned by forms not belonging to $E$, a contradiction.
Since there are at least three classes of size two, at least six odd factors have length greater than three.
\end{proof}

\section{Elementary $p$-Groups}\label{sec:weights}

We first consider the relation between Conjecture~\ref{conj:length} and a conjecture of Alon, Linial and Meshulam on permanents.
For this purpose we need the following result.

\begin{lemma}\label{lem:edmonds}
Let $T$ be a sequence over $C_p^r$ of length $rp$.
If for every subgroup $H$ of rank $h$ at most $hp$ elements of $T$, counted with multiplicity, belong to $H$, then $T$ is a product of $p$ bases of $C_p^r$.
\end{lemma}
\begin{proof}
By the hypothesis each subsequence $U$ of $T$ has length at most $p$ times the rank of the subgroup spanned by its elements.
By the partition theorem of Edmonds \cite[Theorem~1]{E}, the indices of $T$ can be partitioned into $p$ sets each corresponding to a linearly independent subsequence.
Since $|T|=rp$, each of these subsequences has length $r$ and is a basis.
\end{proof}

Let $e_1,\cdots,e_r$ be a basis of $C_p^r$ and let $g=\sum_{i=1}^r a_ie_i$ with $a_i\in[0,p-1]$.
With the notation of Section~\ref{sec:odd} let
\[
 L_g=\sum_{i=1}^r a_iY_i\quad\text{in}\quad
 \mathbb F_p[C_p^r]=\mathbb F_p[Y_1,\cdots,Y_r]/(Y_1^p,\cdots,Y_r^p).
\]
Since $L_g^p=\sum_{i=1}^r a_i^pY_i^p=0$ for every $g$, every nonsingular linear substitution in the $Y_i$ induces an automorphism of this algebra.
Thus the condition $\prod_{g\mid U}L_g\ne0$ for a sequence $U$ over $C_p^r$ is independent of the choice of the basis.
Alon, Linial and Meshulam \cite[Conjecture~4.3]{ALM} conjectured that for every product $T$ of $p$ bases of $C_p^r$ there exists a subsequence $U$ of $T$ such that
\begin{equation}\label{eq:bases}
 |U|=r(p-1)\quad\text{and}\quad\prod_{g\mid U}L_g\ne0.
\end{equation}
We recall why \eqref{eq:bases} is equivalent to their formulation in terms of permanents (see also \cite[Section~1.2]{Keevash}).
Let $A$ be the matrix whose columns are the elements of $T$ with respect to $e_1,\cdots,e_r$, one column for each index of $T$.
Let $A'$ be the $r(p-1)$ by $rp$ matrix consisting of $p-1$ equal blocks $A$ one below the other.
Their original conjecture is that $r$ rows over $\mathbb F_p$ can be adjoined to $A'$ so that the resulting square matrix has nonzero permanent.
Expanding the permanent along the last $r$ rows, we see that this implies the existence of a square submatrix of $A'$ of order $r(p-1)$ with nonzero permanent.
Conversely, adjoining the unit rows corresponding to the other $r$ columns we obtain a square matrix with the same permanent as this submatrix.

Let $U$ be any subsequence of $T$ of length $r(p-1)$.
Since $Y_i^p=0$ for every $i$, we have $\prod_{g\mid U}L_g=a(Y_1\cdots Y_r)^{p-1}$ for some $a\in\mathbb F_p$.
The permanent of the submatrix of $A'$ corresponding to $U$ is $((p-1)!)^r a$.
Indeed, in each product contributing to $a$ the $p-1$ columns from which $Y_i$ is taken can be assigned to the $p-1$ equal rows corresponding to $i$ in $(p-1)!$ ways, independently for every $i$.
Since $(p-1)!\ne0$ in $\mathbb F_p$, the two assertions are equivalent.

The following lemma is a special case of a result of Jafari \cite[Theorem~A]{J}.

\begin{lemma}\label{lem:jafari}
Let $r\le3$ and let $T$ be a product of $p$ bases of $C_p^r$.
Then there exists a basis $B\mid T$ such that $\prod_{g\mid TB^{-1}}L_g\ne0$.
\end{lemma}

In the following proposition we need only \eqref{eq:bases}, without any assumption on $TU^{-1}$.

\begin{proposition}\label{prop:three}
Let $p$ be a prime and let $n\in\mathbb N$.
Suppose that for every product $T$ of $p$ bases of $C_p^n$ there exists $U\mid T$ satisfying \eqref{eq:bases} with $r=n$.
Then $N_1(C_p^r)=rp$ and $K_1(C_p^r)=r$ for every $r\in[1,n]$.
In particular, $N_1(C_p^r)=rp$ and $K_1(C_p^r)=r$ hold for every prime $p$ and every $r\in[1,3]$.
\end{proposition}
\begin{proof}
For every $r\ge1$ and every basis $e_1,\cdots,e_r$ of $C_p^r$ the sequence $e_1^p\cdots e_r^p$ has a unique factorization, whence $N_1(C_p^r)\ge rp$.
For $p=2$, removing one element from each factor of a unique factorization zero-sum sequence $S$ we obtain a zero-sum free sequence and hence a linearly independent sequence.
Its length is at least $|S|/2$, so $|S|\le2r$.
Thus $N_1(C_2^r)=2r$ and $K_1(C_2^r)=r$.

Let now $p$ be odd.
We first show that the hypothesis holds with $n$ replaced by any $r\in[1,n-1]$.
Let $e_1,\cdots,e_n$ be a basis of $C_p^n$ and let $T$ be a product of $p$ bases of $\langle e_1,\cdots,e_r\rangle$.
Adjoining $e_{r+1},\cdots,e_n$ to each of the $p$ bases we obtain a product $T'=Te_{r+1}^p\cdots e_n^p$ of $p$ bases of $C_p^n$.
By hypothesis there exists $U'\mid T'$ of length $n(p-1)$ with $\prod_{g\mid U'}L_g\ne0$.
Since $Y_j^p=0$ for every $j\in[1,n]$, the product is a nonzero multiple of $(Y_1\cdots Y_n)^{p-1}$.
For every $j\in[r+1,n]$ we have $L_{e_j}=Y_j$ and no $L_g$ with $g\mid T$ involves $Y_j$.
Therefore, $v_{e_j}(U')=p-1$ for every such $j$.
Thus $U'=Ue_{r+1}^{p-1}\cdots e_n^{p-1}$ with $U\mid T$ and $|U|=r(p-1)$.
It follows that $\prod_{g\mid U}L_g\ne0$ in the first $r$ variables, since otherwise $\prod_{g\mid U'}L_g=0$.

By Theorem~\ref{thm:uniform} we have $N_1(C_p)<p+1$, whence $N_1(C_p)=p$.
Assume to the contrary that $N_1(C_p^r)>rp$ for some $r\in[1,n]$ and let $r$ be the smallest such integer.
Let $S=S_1\cdots S_l$ be the unique irreducible factorization of a sequence over $G\setminus\{0\}$ with $G=C_p^r$ and $|S|=rp+t$, where $t\ge1$.

We show that for each proper subgroup $H$ of $G$ of rank $h$ at most $hp$ elements of $S$ belong to $H$.
This is clear for $H=\{0\}$.
For $H\ne\{0\}$ let $U_i$ consist of all elements of $S_i$ belonging to $H$.
Let $V_i=U_i$ if $U_i=1$ or $U_i=S_i$, and let $V_i=U_i\cdot(-\sigma(U_i))$ otherwise.
In the latter case $\sigma(U_i)\ne0$ by the minimality of $S_i$.
We assert that $V_1\cdots V_l$ has a unique factorization over $H\setminus\{0\}$.
Indeed, let $W$ be a zero-sum subsequence of $V_1\cdots V_l$.
Replacing in $W$ each adjoined element $-\sigma(U_i)$ by $S_iU_i^{-1}$ preserves the sum.
The resulting subsequence of $S$ is therefore a product of whole factors $S_i$.
For each $i$ it contains all or none of the indices of $S_i$, so $W$ contains all or none of the indices of $V_i$.
In particular, every nonempty $V_i$ is minimal zero-sum and the assertion follows.
Since $h<r$, by the minimality of $r$ we obtain $\sum_{i=1}^l|U_i|\le\sum_{i=1}^l|V_i|\le N_1(H)=hp$.

Since $|S|>rp$, there exists $T\mid S$ with $|T|=rp$.
For every proper subgroup $H$ of rank $h$ at most $hp$ elements of $T$ belong to $H$.
This together with $|T|=rp$ implies by Lemma~\ref{lem:edmonds} that $T$ is a product of $p$ bases.
Thus there exists $U\mid T$ satisfying \eqref{eq:bases}.
In the group algebra of Section~\ref{sec:odd} the part of degree one of $1-X^g=1-\prod_i(1-Y_i)^{a_i}$ is $L_g$.
Since all monomials of degree greater than $r(p-1)$ vanish, we obtain
\[
 P(U)=\prod_{g\mid U}L_g=aY_1^{p-1}\cdots Y_r^{p-1}
     =a\sum_{g\in G}X^g
\]
for some $a\in\mathbb F_p\setminus\{0\}$, where $(1-X^{e_i})^{p-1}=\sum_{j=0}^{p-1}X^{je_i}$.
On the other hand, by \eqref{eq:odd} at least $r+t+2$ of the $S_i$ have odd length.
Since $|SU^{-1}|=r+t$, some odd factor $S_i$ divides $U$.
Every zero-sum subsequence of $U$ is a product of whole factors of $S$.
Those not containing $S_i$ are paired with those containing $S_i$ by adjoining $S_i$, so that $[X^0]P(U)=0$ by \eqref{eq:trace}, a contradiction.
Therefore, $N_1(C_p^r)=rp$ and $K_1(C_p^r)=N_1(C_p^r)/p=r$ for every $r\in[1,n]$.
For $n=3$ the hypothesis follows from Lemma~\ref{lem:jafari} by letting $U=TB^{-1}$.
This proves the last assertion.
\end{proof}

For larger ranks we shall use estimates for the lengths of the factors of a unique factorization zero-sum sequence.
Let $G$ be a nontrivial finite abelian group and let $\widehat G$ denote the group of complex characters of $G$.
For a function $f$ on $\widehat G$ let $\mathbb E f=|G|^{-1}\sum_{\chi\in\widehat G}f(\chi)$, and let $\chi_0$ be the principal character.
We have $\mathbb E\chi(g)=1$ if $g=0$ and $\mathbb E\chi(g)=0$ otherwise.
Indeed, the values on a basis of cyclic summands range independently over the roots of unity of the corresponding orders.

\begin{lemma}\label{lem:product}
Let $S$ be a unique factorization zero-sum sequence over $G\setminus\{0\}$ and let $S=S_1\cdots S_l$ be the irreducible factorization of $S$.
For each $i\in[1,l]$ let $f_i(\chi)=\sum_{g\in\Sigma_0(S_i)}a_{i,g}\chi(g)$ with $a_{i,g}\in\mathbb C$, $f_i\ge0$ on $\widehat G$ and $\mathbb E f_i>0$.
Then
\[
 \prod_{i=1}^l\frac{f_i(\chi_0)}{\mathbb E f_i}\le |G|.
\]
\end{lemma}
\begin{proof}
Let $g_i=\sigma(V_i)$ with $V_i\mid S_i$ for every $i\in[1,l]$.
If $g_1+\cdots+g_l=0$, then $V_1\cdots V_l$ is zero-sum and hence $V_i=1$ or $V_i=S_i$ for each $i$ by uniqueness.
Thus $g_1=\cdots=g_l=0$.
By the orthogonality of characters we obtain
\[
 \frac1{|G|}\prod_{i=1}^l f_i(\chi_0)
 \le\mathbb E\Big(\prod_{i=1}^l f_i\Big)
 =\prod_{i=1}^l a_{i,0}=\prod_{i=1}^l\mathbb E f_i.
\]
\end{proof}

For a minimal zero-sum sequence $U=g_1\cdot\ldots\cdot g_n$ let $A=\{0,g_1,g_1+g_2,\cdots,g_1+\cdots+g_{n-1}\}$.
By minimality $|A|=n$.
Every difference of two partial sums is of the form $\pm\sigma(V)$ with $V\mid U$, whence $A-A\subseteq\Sigma_0(U)$ since $-\sigma(V)=\sigma(UV^{-1})$.
Thus we may use the following function in Lemma~\ref{lem:product}.
\begin{equation}\label{eq:prefix}
 f(\chi)=\left|\sum_{x\in A}\chi(x)\right|^2,\qquad
 \mathbb E f=n,\qquad f(\chi_0)=n^2.
\end{equation}
Let $S=S_1\cdots S_l$ be as in Lemma~\ref{lem:product}.
For every $i\in[1,l]$, arrange the elements of $S_i$ in any order and let $A_i$ be the set of partial sums of lengths $0,\cdots,|S_i|-1$.
It follows from Lemma~\ref{lem:product} and \eqref{eq:prefix} that
\begin{equation}\label{eq:product}
 \prod_{i=1}^l |S_i|\le |G|.
\end{equation}
Gao and Wang \cite[proof of Proposition~8]{GW} refer to \cite[Proposition~6]{NS} and \cite[Lemma~2]{G97} for \eqref{eq:product}.
The proof of Gao, Geroldinger and Wang \cite[Lemma~3.9(1)]{GGW} uses the fact that the sums $x_1+\cdots+x_l$ with $x_i\in A_i$ are pairwise distinct.
Indeed, if $\sum_{i=1}^l(x_i-y_i)=0$ with $x_i,y_i\in A_i$, then $x_i-y_i\in\Sigma_0(S_i)$ for each $i$, so uniqueness forces $x_i=y_i$ for all $i$.
Thus equality in \eqref{eq:product} implies $\Sigma_0(S)=G$.

\begin{lemma}\label{lem:equality}
Let $S=S_1\cdots S_l$ be the irreducible factorization of a unique factorization zero-sum sequence $S$ over $G\setminus\{0\}$.
Then $\prod_{i=1}^l|S_i|=|G|$ if and only if for every $\chi\in\widehat G\setminus\{\chi_0\}$ there exists an $i=i(\chi)\in[1,l]$ such that the values $\chi(g)$, $g\mid S_i$, are all equal and different from $1$.
\end{lemma}
\begin{proof}
Let $A_i$ be the set of partial sums of $S_i$ as in \eqref{eq:prefix}.
By the proof of Lemma~\ref{lem:product} with $f_i(\chi)=|\sum_{x\in A_i}\chi(x)|^2$, equality holds in \eqref{eq:product} if and only if $\prod_{i=1}^l\sum_{x\in A_i}\chi(x)=0$ for every $\chi\ne\chi_0$.
This equivalence holds for every arrangement of the elements of each $S_i$.
Suppose that equality holds and let $\chi\ne\chi_0$.
We assert that there exists $i\in[1,l]$ such that $\sum_{x\in A_i}\chi(x)=0$ for every arrangement of $S_i$.
Otherwise for each $i$ we could arrange the elements of $S_i$ so that $\sum_{x\in A_i}\chi(x)\ne0$.
Since these arrangements can be made independently, we would have $\prod_{i=1}^l\sum_{x\in A_i}\chi(x)\ne0$, a contradiction.
Interchanging the first two elements $g,g'$ of $S_i$ changes only the first partial sum, whence $\chi(g)=\chi(g')$.
Since any two elements can be placed first, $\chi$ is constant on $S_i$.
The common value is different from $1$, since otherwise $\sum_{x\in A_i}\chi(x)=|S_i|\ne0$.

Conversely, let $\chi\ne\chi_0$ and let $i$ be such that $\chi(g)=z\ne1$ for every $g\mid S_i$.
Then $z^{|S_i|}=\chi(\sigma(S_i))=1$, whence $\sum_{x\in A_i}\chi(x)=\sum_{h=0}^{|S_i|-1}z^h=0$.
Thus equality holds in \eqref{eq:product}.
\end{proof}

When equality holds and all $|S_i|$ are prime, the sets $A_i$ contain $0$ and every element of $G$ has a unique representation as a sum with one element from each $A_i$.
A theorem of R\'edei implies that the $A_i$ can then be ordered so that each $A_1+\cdots+A_i$ is a subgroup of $G$ \cite[Theorem~1 and the paragraph following it]{CS}.
In Section~\ref{sec:groups} we use Lemma~\ref{lem:equality} to determine the cosets containing the elements of the individual $S_i$.

Let $G=C_p^r$, where $p\ge5$ is a prime.
If $|U|=3$, we can improve the estimate obtained from \eqref{eq:prefix}.
Let $j$ be the integer nearest to $p/3$ and let
\[
 b_p=\big(1+2\cos(2\pi j/p)\big)^2,\qquad c_p=\frac{9-b_p}{3-b_p}.
\]
The number $b_p$ is the minimum squared modulus of a sum of three $p$th roots of unity.

\begin{lemma}\label{lem:three}
Let $p\ge5$ be prime and let $U$ be a minimal zero-sum sequence of length three over $C_p^r$.
There exists a function as in Lemma~\ref{lem:product} with $f(\chi_0)/\mathbb E f=c_p$.
Moreover, $3<c_p<17/5$, $c_5>23/7$ and $c_7>29/9$.
\end{lemma}
\begin{proof}
Let $a\le b\le d$ be the lengths of the three successive arcs between three $p$th roots of unity, measured in units of $2\pi/p$ and arranged in nondecreasing order.
If two roots coincide, one of the arcs has length zero, and if all three coincide, we take $a=b=0$ and $d=p$.
Then $a+b+d=p$ and $b<p/2$.
The squared modulus of the sum is $3+2(\cos(2\pi a/p)+\cos(2\pi b/p)+\cos(2\pi d/p))$.
Since
\[
 \cos(2\pi a/p)+\cos(2\pi d/p)=-2\cos(\pi b/p)\cos(\pi(d-a)/p),
\]
replacing $a,d$ by $a+1,d-1$ strictly decreases the squared modulus if $d-a\ge2$.
Thus at the minimum two arcs have length $j$ and the three roots may be rotated to $1,\exp(\pm2\pi\mathrm i j/p)$.
This proves that the minimum is $b_p$.
For $p=5$ the minimum is $(3-\sqrt5)/2>3/8$.
For $p=7$ we have $1+2\cos(4\pi/7)=1-2\sin(\pi/14)>1-22/49$, whose square exceeds $3/10$.
For all $p\ge7$ the estimate $|1+2\cos(2\pi j/p)|\le 4\pi/(3p)$ follows from $|j-p/3|=1/3$ by comparison with $2\cos(2\pi/3)$.
Hence $0<b_p<1/2$ for all $p\ge5$, since $p$ is not divisible by $3$.
Subtracting $b_p$ from the function in \eqref{eq:prefix} preserves nonnegativity and changes the ratio to $(9-b_p)/(3-b_p)=c_p$.
This proves the asserted bounds on $c_p$.
\end{proof}

\begin{proposition}\label{prop:count}
Let $p\ge5$ be a prime and let $S$ be a unique factorization zero-sum sequence over $C_p^r\setminus\{0\}$.
Suppose that the irreducible factorization $S=S_1\cdots S_l$ of $S$ contains $q$ odd factors.
For every $m\in[1,q]$ we have
\begin{equation}\label{eq:factor}
 c_p^{m-1}\big(|S|-3(m-1)\big)\le p^r.
\end{equation}
\end{proposition}
\begin{proof}
We may assume that $|S_i|$ is odd for every $i\in[1,m]$.
Let $n_i=|S_i|$ for every $i\in[1,l]$ and let $c=c_p$.
Let $w(3)=c$ and $w(n)=n$ for $n\ge2$ with $n\ne3$.
By \eqref{eq:prefix} and Lemmas~\ref{lem:product} and~\ref{lem:three}, $\prod_{i=1}^l w(n_i)\le p^r$.
For $a\ge3$ and $b\ge2$ we have $w(a)w(b)\ge ab\ge a+b=w(a+b)$.
Thus we may add $n_{m+1},\cdots,n_l$ to $n_1$ without increasing the product.
Each of the resulting $m$ integers is $3$ or at least $5$.
For $a,b\ge5$ we have $ab/(a+b-3)\ge25/7>c$ since the quotient increases in each variable.
Hence replacing $a,b$ by $3,a+b-3$ does not increase the product either.
Repeating this we obtain $m-1$ integers equal to $3$ and one equal to $|S|-3(m-1)$, proving \eqref{eq:factor}.
\end{proof}

Combining \eqref{eq:odd} with Proposition~\ref{prop:count}, we obtain the following upper bound for $N_1(C_p^r)$.

\begin{theorem}\label{thm:bound}
For every prime $p\ge5$ and every $r\ge1$ we have
\[
 N_1(C_p^r)\le\max\left\{rp,\ r(p-1+\log_{c_p}p)-1-\log_{c_p}\big(4+r(p-3\log_{c_p}p)\big)\right\}.
\]
\end{theorem}
\begin{proof}
We may assume that $|S|=N_1(C_p^r)=rp+t$ with $t\ge1$ for a unique factorization zero-sum sequence $S$ over $C_p^r\setminus\{0\}$.
Let $q$ be the number of odd factors.
By \eqref{eq:odd} and $c_p^q\le p^r$ from the proof of Proposition~\ref{prop:count}, we have $r+t+2\le q\le r\log_{c_p}p$.
Since $3^p>p^3$ for $p\ge5$, we have $p>3\log_{c_p}p$.
It follows from \eqref{eq:factor} with $m=q$ that
\[
 p^r\ge c_p^{q-1}(|S|-3q+3)
 \ge c_p^{r+t+1}\big(4+r(p-3\log_{c_p}p)\big).
\]
Taking logarithms to base $c_p$ and using $|S|=rp+t$ we obtain the assertion.
\end{proof}

For $p=5,7$ the upper bound in Theorem~\ref{thm:bound} is smaller than that in Theorem~\ref{thm:uniform} for every $r\ge1$.
Let $\alpha=(1+\sqrt5)/2$.
By Lemma~\ref{lem:three} we have $16/5<c_p<17/5<p$, whence $\log_{c_p}p<7/4$ since $(16/5)^7>7^4$.
On the other hand, $\alpha>8/5$ and $(8/5)^5>10$, whence $1-\alpha^{-p}>9/10$.
Since $(8/5)(9/10)^4>1$, we obtain
\[
 p<p-1+\log_{c_p}p<p+\tfrac34<p+1+\log_\alpha(1-\alpha^{-p}).
\]
Since $4+r(p-3\log_{c_p}p)>1$, both expressions in the maximum in Theorem~\ref{thm:bound} are smaller than the upper bound in Theorem~\ref{thm:uniform}.

For every prime $p\ge11$ the bound in Theorem~\ref{thm:uniform} is smaller than that in Theorem~\ref{thm:bound} for all sufficiently large $r$.
Indeed, by the proof of Lemma~\ref{lem:three} we have $b_p\le(4\pi/(3p))^2<1/6$, whence $c_p<53/17<\sqrt p$.
Since $p>3\log_{c_p}p$, we have $\lim_{r\to\infty}r^{-1}\log_{c_p}(4+r(p-3\log_{c_p}p))=0$.
Thus the right hand side of the inequality in Theorem~\ref{thm:bound} divided by $r$ tends to $p-1+\log_{c_p}p>p+1$.

For $p=7$ we shall use $c_7>29/9$ in \eqref{eq:factor} to prove Theorem~\ref{thm:elementary}.
For $p=5$ we need a further estimate for the factors of length greater than three.
Let $S$ be a unique factorization zero-sum sequence over $C_5^{16}\setminus\{0\}$ with $|S|>80$.
In the proof of Proposition~\ref{prop:sixteen} we shall see that if no factor has length $27$, then every factor has length at most $25$.
We therefore consider $25$ fifth roots of unity $z_1,\cdots,z_{25}$ with $z_1\cdots z_{25}=1$.
Let $E_0=1$ and let $E_j=\sum_{|I|=j}\prod_{i\in I}z_i$ for $j\in[1,25]$, where the sum is taken over all $j$-element subsets $I$ of $[1,25]$.
Since $\prod_{i\notin I}z_i=\overline{\prod_{i\in I}z_i}$, we have $\Re E_{25-j}=\Re E_j$.
Thus, apart from the constant, it suffices to consider $j\in[1,12]$.

In the proof of Lemma~\ref{lem:five} we shall use positive integers $u_0,\cdots,u_{12}$ for which the function $F$ in the following lemma is nonnegative.
For a minimal zero-sum sequence of length $25$ we need a function $f$ as in Lemma~\ref{lem:product} such that
\[
 \frac{f(\chi_0)}{\mathbb E f}=\frac{\sum_{j=0}^{12}u_j}{u_0}>\frac{23}{7}\left(\frac{17}{15}\right)^{22}.
\]
For lengths from $13$ to $24$ we shall use $5u_{j+1}\le6u_j$ for $1\le j\le11$ to estimate $\mathbb E f$ by summing a geometric series.
Let $u_0=10$ and
\[
 (u_1,\cdots,u_{12})=(22,26,30,35,41,44,47,50,52,54,55,56).
\]
Clearly, $\sum_{j=0}^{12}u_j=522$ and $5u_{j+1}\le6u_j$ for every $j\in[1,11]$.

\begin{lemma}\label{lem:finite}
Let $\zeta=\exp(2\pi\mathrm i/5)$.
If $z_i^5=1$ for every $i\in[1,25]$ and $z_1\cdots z_{25}=1$, then
\[
 F(z_1,\cdots,z_{25})=\sum_{j=0}^{12}\frac{u_j}{\binom{25}{j}}\Re E_j
 \ge\frac{3-\sqrt5}{4}>\frac{763}{4000}.
\]
Equality in the first inequality holds if and only if $z_1=\cdots=z_{25}=\zeta$ or $z_1=\cdots=z_{25}=\zeta^{-1}$.
\end{lemma}

\begin{proof}
Let $(z_1,\cdots,z_{25})$ be such that $F$ is as small as possible and, subject to this condition, $\Re E_1$ is as large as possible.
We assert that $z_i/z_j\in\{1,\zeta,\zeta^{-1}\}$ for all $i,j\in[1,25]$.
Otherwise we may assume that $z_1/z_2=\zeta^2$.
Then $z_1=c\zeta$ and $z_2=c\zeta^{-1}$ for some $c$ with $c^5=1$.
For $h=0,1,2$ replace $z_1,z_2$ by $c\zeta^h,c\zeta^{-h}$.
Clearly the product of the $25$ roots remains unchanged.
Let $E'_j$ denote the $j$-th elementary symmetric function of $z_3,\cdots,z_{25}$, where $E'_0=1$ and $E'_{-1}=E'_{-2}=0$.
Then the new value of $E_j$ is
\[
 E'_j+2c\cos(2\pi h/5)E'_{j-1}+c^2E'_{j-2}\qquad (0\le j\le12).
\]
Thus $F$ is an affine function of $\cos(2\pi h/5)$.
Since $\cos(4\pi/5)<\cos(2\pi/5)<1$ and $F$ takes its minimum for $h=1$, we obtain the same value of $F$ for $h=0,1,2$.
But $\Re c\ne0$, whence $\Re E_1$ is larger for $h=0$ or $h=2$ than for $h=1$, a contradiction.
The same assertion on $z_i/z_j$ holds if we choose a minimum point of $F$ with $\Re E_1$ as small as possible, since in this case one of the choices $h=0,2$ would make $\Re E_1$ smaller.

Since $z_1\zeta$ and $z_1\zeta^{-1}$ cannot both occur, we have $z_i\in\{\zeta^a,\zeta^{a+1}\}$ for all $i\in[1,25]$ and some $a\in[0,4]$.
Let $b=|\{i\in[1,25]\mid z_i=\zeta^{a+1}\}|$.
Since $1=z_1\cdots z_{25}=\zeta^{25a+b}$, we have $5\mid b$.
Taking complex conjugates replaces $a$ by $-a-1$ modulo $5$ and $b$ by $25-b$ without changing $F$ or $\Re E_1$.
Thus we may assume that $b\in\{0,5,10\}$.

If $b=0$, then, collecting the $u_j$ according to $j$ modulo $5$, we obtain
\[
 F=105+208\Re\zeta^a+209\Re\zeta^{2a}
 =\begin{cases}
 522 & \text{if } a=0,\\
 (3-\sqrt5)/4 & \text{if } a=1,4,\\
 (3+\sqrt5)/4 & \text{if } a=2,3.
 \end{cases}
\]

Let $b=5$ or $10$.
We shall show that $F>1/4$.
A product of $j$ roots, exactly $h$ of which are equal to $\zeta^{a+1}$, is $\zeta^{aj+h}$.
Since $\binom{b}{h}\binom{25-b}{j-h}/\binom{25}{j}=\binom{j}{h}\binom{25-j}{b-h}/\binom{25}{b}$, we have
\[
 16\binom{25}{b}F=\sum_{j=0}^{12}u_j\sum_{h=0}^{\min\{j,b\}}
 \binom{j}{h}\binom{25-j}{b-h}\,16\Re\zeta^{aj+h}.
\]
Let $x=9-4\sqrt5>0$.
For $t\equiv0,\pm1,\pm2\pmod5$ the values of $16\Re\zeta^t$ are $16$, $5-x$ and $-13+x$, respectively.
For example, for $a=0$ and $b=5$, collecting the summands according as $h\equiv0,\pm1,\pm2\pmod5$, we obtain
\[
 16\binom{25}{5}F=6368383\cdot16+9836533(5-x)+11528944(-13+x).
\]
In the same way we obtain the following values of $16\binom{25}{b}F$.
\[
\renewcommand{\arraystretch}{1.14}
\begin{array}{|c|r|r|}
\hline
 a & b=5 & b=10\\ \hline
 0 & 1200521+1692411x & 34888954+36820734x\\ \hline
 1 & 528318+64738x & 15094582+12353082x\\ \hline
 2 & 494440+183080x & 38810715+51561745x\\ \hline
 3 & 529247+142357x & 18770493+17105703x\\ \hline
 4 & 744849+51539x & 21494756+15389236x\\ \hline
\end{array}
\]
Since $4\binom{25}{5}=212520$ and $4\binom{25}{10}=13075040$, it follows that $F>1/4$.

Therefore, $\min F=(3-\sqrt5)/4>763/4000$ since $\sqrt5<2237/1000$.
It follows from the case $b=0$ that among the minimum points of $F$ both the largest and the smallest values of $\Re E_1$ are $25\Re\zeta$.
Hence every minimum point satisfies the maximality condition on $\Re E_1$.
Thus $z_i/z_j\in\{1,\zeta,\zeta^{-1}\}$ for all $i,j$ at every minimum point, and the assertion on equality follows from the case $b=0$.
\end{proof}

\begin{lemma}\label{lem:five}
Let $U$ be a minimal zero-sum sequence over $C_5^r$ of length $n\ge3$.
There exists a function as in Lemma~\ref{lem:product} such that
\[
 \frac{f(\chi_0)}{\mathbb E f}\ge \frac{23}{7}\left(\frac{17}{15}\right)^{\min\{n-3,22\}}.
\]
For $5\le n\le21$ the right hand side can be multiplied by $7/6$.
For $n\ge25$ the ratio $522/10$ is attainable.
\end{lemma}
\begin{proof}
For $n=3$ this follows from Lemma~\ref{lem:three}.
For $n=4$ the ratio in \eqref{eq:prefix} is $4>(23/7)(17/15)$.
For $5\le n\le12$ the ratio $n$ in \eqref{eq:prefix} suffices even for the stronger bound.
Indeed, $(23/6)(17/15)^{n-3}/n$ is less than $1$ at $n=5,12$, and the ratio of consecutive values is $17n/(15(n+1))$, which increases with $n$.

Let now $n\ge13$ and let $m=\min\{n,25\}$.
Since $m\le n$, there is a decomposition $U=V_1\cdots V_m$ with all $V_i$ nonempty.
Let $x_i=\sigma(V_i)$ for $1\le i\le m$ and $x_i=0$ for $m<i\le25$.
Since $\sum_i x_i=0$, we have $f(\chi)=F(\chi(x_1),\cdots,\chi(x_{25}))>0$ by Lemma~\ref{lem:finite}.
Each product $\prod_{i\in I}\chi(x_i)$ and its conjugate are values of $\chi$ at sums of complementary subsequences of $U$, so $f$ has the required form.
By the minimality of $U$, for $I\subseteq[1,25]$ with $1\le |I|\le12<m$ we have $\sum_{i\in I}x_i=0$ if and only if $I\subseteq[m+1,25]$.
Therefore, by the orthogonality of characters we obtain
\[
 f(\chi_0)=522,\qquad
 \mathbb E f=10+\sum_{j=1}^{12}u_j\frac{\binom{25-m}{j}}{\binom{25}{j}},
\]
where $\binom{a}{j}=0$ for $0\le a<j$.
Let $13\le m\le24$.
For $1\le j<25-m$ the ratio of the $(j+1)$st summand to the $j$th is $\frac{u_{j+1}}{u_j}\frac{25-m-j}{25-j}\le\frac65\frac{24-m}{24}=\frac{24-m}{20}$.
Since the first summand is $22(25-m)/25$, by summing a geometric series we obtain
\[
 \mathbb E f\le10+\frac{22(25-m)}{25}\frac{20}{m-4}
 =\frac{2000-38m}{5(m-4)}.
\]
For $m=25$ we have $\mathbb E f=10$ and equality holds.
Hence $f(\chi_0)/\mathbb E f\ge B_m$ for $13\le m\le25$, where
\[
 B_m=\frac{1305(m-4)}{1000-19m},\qquad
 \frac{B_{m+1}}{B_m}=1+\frac{924}{(m-4)(981-19m)}\quad(m<25).
\]
Since $(m-4)(981-19m)$ increases by $1038-38m>0$ for $13\le m\le23$, the ratio of consecutive values of $B_m(15/17)^{m-3}$ decreases.
Thus on each of the intervals $[13,21]$ and $[21,25]$ the minimum is attained at an endpoint.
Since
\[
 B_{13}>14>\frac{23}{6}\left(\frac{17}{15}\right)^{10},\quad
 B_{21}>\frac{73}{2}>\frac{23}{6}\left(\frac{17}{15}\right)^{18},\quad
 B_{25}=\frac{522}{10}>\frac{23}{7}\left(\frac{17}{15}\right)^{22},
\]
we obtain $B_m>(23/6)(17/15)^{m-3}$ for $13\le m\le21$ and $B_m>(23/7)(17/15)^{m-3}$ for $21\le m\le25$.
For $n\ge25$ we have $m=25$ and $f(\chi_0)/\mathbb E f=522/10$.
\end{proof}

\begin{proposition}\label{prop:sixteen}
Let $S$ be a unique factorization zero-sum sequence over $C_5^{16}\setminus\{0\}$ with $|S|>80$.
Then $|S|=81$ and $S$ has eighteen factors of length three and one of length $27$.
\end{proposition}
\begin{proof}
Let $S=S_1\cdots S_l$ be the irreducible factorization of $S$.
We may assume that $|S_i|$ is odd if and only if $i\in[1,q]$.
Let $n_i=|S_i|$ for $i\in[1,l]$, $c=23/7$ and $\rho=17/15$.
By \eqref{eq:odd} we have $q\ge19$.
If $q\ge20$, then by \eqref{eq:factor} with $m=20$ and Lemma~\ref{lem:three} we have $5^{16}\ge c_5^{19}(|S|-57)>24c^{19}>5^{16}$, a contradiction.
Therefore, $q=19$ and $|S|=81$ by \eqref{eq:odd}.
Hence
\[
 \sum_{i=1}^{19}(n_i-3)+\sum_{i=20}^l n_i=24.
\]
If some $n_i=27$, the assertion follows.
Otherwise $n_i\le25$ for $i\le19$ and $n_i\le24$ for $i>19$.
If $l=19$ and $n_i\in\{3,23,25\}$ for every $i$, then $24=20a+22b$ for some nonnegative integers $a,b$, a contradiction.
Thus $l>19$ or $5\le n_i\le21$ for some $i\le19$.

By Lemma~\ref{lem:five}, for every $i\in[1,19]$ there exists a function $f_i$ as in Lemma~\ref{lem:product} such that $f_i(\chi_0)/\mathbb E f_i\ge c\rho^{n_i-3}$.
For $5\le n_i\le21$ this lower bound can be multiplied by $7/6$.
For $i>19$ we may choose $f_i$ such that $f_i(\chi_0)/\mathbb E f_i\ge(7/6)\rho^{n_i}$.
Indeed, for $n_i=2$ this follows from \eqref{eq:prefix} since $2>(7/6)\rho^2$, and for $4\le n_i\le24$ from Lemma~\ref{lem:five} since $c>(7/6)\rho^3$.
Thus the factor $7/6$ occurs at least once and the sum of the exponents of $\rho$ is $24$.
By Lemma~\ref{lem:product} we obtain $5^{16}\ge(7/6)c^{19}\rho^{24}>5^{16}$, a contradiction.
\end{proof}

Let $e_1,\cdots,e_{16}$ be a basis of $C_5^{16}$.
Since $e_1^5\cdots e_{16}^5$ has a unique factorization, it follows from Proposition~\ref{prop:sixteen} that
\[
 80\le N_1(C_5^{16})\le81.
\]
Proposition~\ref{prop:sixteen} does not decide whether $81$ is attained.
However, the fact that $S$ in Proposition~\ref{prop:sixteen} has no factor of length five suffices to determine $N_1(C_5^{15})$.

\begin{proof}[Proof of Theorem~\ref{thm:elementary}]
By Proposition~\ref{prop:three} we may assume that $r\ge4$.
For each prime in the assertion it suffices to prove the upper bound for the largest $r$ in the corresponding range.
Indeed, let $e_1,\cdots,e_r$ be a basis of $C_p^r$.
If $S$ is a unique factorization zero-sum sequence over $\langle e_1,\cdots,e_j\rangle\setminus\{0\}$ with $j<r$, then so is $Se_{j+1}^p\cdots e_r^p$ over $C_p^r\setminus\{0\}$.
This follows from the fact that every zero-sum subsequence of $Se_{j+1}^p\cdots e_r^p$ contains either all or none of the $p$ elements equal to $e_i$ for every $i\in[j+1,r]$.

Let $p=5$.
If $N_1(C_5^{15})>75$, then by the above argument there is a unique factorization zero-sum sequence over $C_5^{16}\setminus\{0\}$ of length greater than $80$ with a factor $e_{16}^5$, a contradiction to Proposition~\ref{prop:sixteen}.

Let $p\ge7$ and assume to the contrary that $|S|=rp+t$, where $t\ge1$, for a unique factorization zero-sum sequence $S$ over $C_p^r\setminus\{0\}$.
Let $q$ denote the number of odd factors of $S$.

Suppose first that $p=7$ and $r=9$.
If $q\ge14$, then by \eqref{eq:factor} with $m=14$ and Lemma~\ref{lem:three} we have
\[
 7^9\ge c_7^{13}(|S|-39)>25(29/9)^{13}>7^9,
\]
a contradiction.
Thus $q\le13$.
By Proposition~\ref{prop:low} we have $t=1$ and at least six odd factors have length at least five.
By \eqref{eq:odd} and $q\equiv |S|\pmod2$ we obtain $q=12$.
Hence in \eqref{eq:product} there are six factors of length at least five and six further factors of length at least three.
Adding the lengths of the even factors to the length of one of the first six factors does not increase the product, since $ab\ge a+b$ for $a,b\ge2$.
Let $a$ be the largest of the resulting twelve integers.
Since $a\ge5$, we may count $a$ among the six integers with lower bound five.
For any other integer $b$ exceeding its lower bound, replacing $a,b$ by $a+1,b-1$ decreases the product.
Repeating this until the other eleven integers attain their lower bounds and using $|S|=64$, we obtain
\[
 7^9\ge 5^5\cdot3^6(64-5\cdot5-6\cdot3)=5^5\cdot3^6\cdot21>7^9,
\]
a contradiction.

Let now $p\ge11$ and $4\le r\le6$ be as in Theorem~\ref{thm:elementary}.
By Proposition~\ref{prop:low} we have $q\ge r+5$.
Thus by \eqref{eq:factor} with $m=r+5$ and Lemma~\ref{lem:three},
\[
 p^r\ge c_p^{r+4}\big(|S|-3(r+4)\big)>3^{r+4}\big((p-3)r-11\big).
\]
For $r=4,5,6$ the upper endpoints for $p$ are $23,13,11$ in that order.
At $p=11$ and at the corresponding upper endpoint we have $3^{r+4}((p-3)r-11)-p^r>0$ in each case.
The same strict inequality holds throughout each interval by concavity in $p$, a contradiction.
This proves the length bound, and the assertion on the cross number follows from $k(S)=|S|/p$.
\end{proof}

The proof for $p\ge11$ also yields $N_1(C_p^3)=3p$ for $11\le p\le73$ independently of Lemma~\ref{lem:jafari}.
Indeed, if a unique factorization zero-sum sequence $S$ over $C_p^3\setminus\{0\}$ has length greater than $3p$, then $q\ge8$ by Proposition~\ref{prop:low}.
By \eqref{eq:factor} with $m=8$ we obtain $p^3>3^7(3p-20)$.
But $3^7(3p-20)-p^3$ is concave and positive at $p=11,73$.
For $p=5,7$ the results on $C_5^{15}$ and $C_7^9$ imply the assertion for $r=3$ by adjoining factors as in the proof of Theorem~\ref{thm:elementary}.

\section{Finite Abelian $p$-Groups}\label{sec:groups}

Let $p$ be a prime and let $G=\langle e_1\rangle\oplus\cdots\oplus\langle e_r\rangle$ with $\ord(e_i)=p^{a_i}$ and $a_i\in\mathbb N$ for every $i\in[1,r]$.
Let
\[
 k^*(G)=\sum_{i=1}^r(1-p^{-a_i})=\frac{p-1}{p}K_1^*(G).
\]

\begin{lemma}\label{lem:weight}
Let $T$ be a sequence over $G\setminus\{0\}$.
If $P(T)\ne0$ in $\mathbb F_p[G]$, then $k(T)\le k^*(G)$.
\end{lemma}
\begin{proof}
Assign weight $p^{-a_i}$ to $Y_i$ in the monomial basis of Section~\ref{sec:odd}, so that $\prod_{i=1}^rY_i^{b_i}$ has weight $\sum_{i=1}^r b_ip^{-a_i}$.
Let $g=\sum_{i=1}^r m_ie_i\mid T$, where $0\le m_i<p^{a_i}$, and let $\ord(g)=p^b$.
Then $p^{a_i}\mid p^b m_i$.
For $d_i=\max\{a_i-b,0\}$ we have $p^{d_i}\mid m_i$ and
\[
 X^g=\prod_{i=1}^r(1-Y_i^{p^{d_i}})^{m_i/p^{d_i}}.
\]
Thus every monomial occurring in $1-X^g$ has weight at least $p^{-b}$, since $p^{d_i-a_i}\ge p^{-b}$.
Every nonzero monomial of $P(T)$ has weight at least $k(T)$, whereas the largest weight of a basis monomial is $\sum_{i=1}^r(p^{a_i}-1)p^{-a_i}=k^*(G)$.
The assertion follows.
\end{proof}

For odd $p$ the following result is obtained by removing an element of maximal order from each odd factor, in a similar way to the proof of \cite[Proposition~1]{G97}.
\begin{proposition}\label{prop:remove}
Let $S$ be a unique factorization zero-sum sequence over $G\setminus\{0\}$ and let $S=S_1\cdots S_l$ be the irreducible factorization of $S$.
For $p=2$ let $I=[1,l]$, and for odd $p$ let $I=\{i\in[1,l]:|S_i|\text{ is odd}\}$.
Then
\[
 k(S)\le k^*(G)+\sum_{i\in I}\frac1{\max\{\ord(g):g\mid S_i\}}.
\]
In particular, if $|S_i|\ge p$ for every $i\in I$, then $k(S)\le K_1^*(G)$.
\end{proposition}
\begin{proof}
For every $i\in I$, choose an element $g_i$ of maximal order in $S_i$.
Let $T=S(\prod_{i\in I}g_i)^{-1}$.
The zero-sum subsequences of $T$ are precisely the products of factors $S_j$ with $j\notin I$.
Each such product has even length.
By \eqref{eq:trace} we have $[X^0]P(T)=2^{l-|I|}$.
If $p=2$ then $|I|=l$, and if $p$ is odd then $2^{l-|I|}\not\equiv0\pmod p$.
Therefore, $P(T)\ne0$.
It follows from Lemma~\ref{lem:weight} that $k(T)\le k^*(G)$, proving the first assertion.
If $|S_i|\ge p$ for every $i\in I$, then $1/\ord(g_i)\le k(S_i)/|S_i|\le k(S_i)/p$.
Hence $(1-1/p)k(S)\le k^*(G)$.
\end{proof}

We now consider equality in $k(S)\le K_1^*(G)$ under the hypothesis on the lengths in Proposition~\ref{prop:remove}.
Let $a=\max_i a_i$, $H_j=\{g\in G\mid p^jg=0\}$ for $j\in[0,a]$ and $r_j=|\{i\in[1,r]\mid a_i\ge j\}|$ for $j\in[1,a]$.
Since $\langle e_i\rangle\cap H_j$ has order $p^{\min\{j,a_i\}}$, we have $H_0=\{0\}$, $H_j/H_{j-1}\cong C_p^{r_j}$ for $j\in[1,a]$ and
\[
 |H_j|=p^{r_1+\cdots+r_j},\qquad
 K_1^*(G)=\sum_{h=1}^a\frac{r_h}{p^{h-1}}.
\]

\begin{proposition}\label{prop:structure}
Let $S$ be a zero-sum sequence over $G\setminus\{0\}$ and let $S=S_1\cdots S_l$ be an irreducible factorization of $S$.
If $p$ is odd, assume that $|S_i|\ge p$ whenever $|S_i|$ is odd.
Then $S$ has a unique factorization and $k(S)=K_1^*(G)$ if and only if the factors can be indexed as $S_{j,i}$ with $j\in[1,a]$ and $i\in[1,r_j]$ so that the following conditions hold.
\begin{enumerate}
\item Each $S_{j,i}$ has length $p$ and all its elements have order $p^j$.
\item For every $j\in[1,a]$ there is a basis $e_{j,1},\cdots,e_{j,r_j}$ of $H_j/H_{j-1}$ such that
\[
 g+H_{j-1}\in e_{j,i}+\langle e_{j,1},\cdots,e_{j,i-1}\rangle
 \qquad\text{for every }i\in[1,r_j]\text{ and }g\mid S_{j,i},
\]
where the subgroup for $i=1$ is $\{0\}$.
\end{enumerate}
\end{proposition}
\begin{proof}
Suppose that $S$ has a unique factorization and $k(S)=K_1^*(G)$.
Let $I$ and $g_i$ be as in the proof of Proposition~\ref{prop:remove}.
Since
\[
 \frac{k(S)}p=k(S)-k^*(G)
 \le\sum_{i\in I}\frac1{\ord(g_i)}
 \le\sum_{i\in I}\frac{k(S_i)}{|S_i|}
 \le\frac1p\sum_{i\in I}k(S_i)\le\frac{k(S)}p,
\]
equality holds throughout.
Thus $I=[1,l]$ and $|S_i|=p$ for every $i$, since $k(S_i)>0$.
Moreover, all elements of $S_i$ have order $\ord(g_i)$ since the smallest of their reciprocal orders equals their average.

Let $n_j$ be the number of factors consisting of elements of order $p^j$ and $T_j$ the product of the factors with elements of order at most $p^j$.
Every zero-sum subsequence of $T_j$ is a product of some of these factors.
Hence $T_j$ has a unique factorization over $H_j\setminus\{0\}$ and we have $p^{n_1+\cdots+n_j}\le |H_j|=p^{r_1+\cdots+r_j}$ by \eqref{eq:product}.
Let $d_0=0$ and $d_j=\sum_{h=1}^j(r_h-n_h)\ge0$ for $j\in[1,a]$.
Since $k(S)=\sum_{j=1}^a n_j/p^{j-1}$, we have
\[
 0=K_1^*(G)-k(S)
 =\sum_{j=1}^a\frac{d_j-d_{j-1}}{p^{j-1}}
 =\sum_{j=1}^{a-1}\frac{p-1}{p^j}d_j+\frac{d_a}{p^{a-1}}.
\]
It follows that $d_j=0$ and therefore $n_j=r_j$ for every $j\in[1,a]$.
In particular, equality holds in \eqref{eq:product} for $T_j$ over $H_j$.

Let $j\in[1,a]$ and let $S_{j,1},\cdots,S_{j,r_j}$ be the factors consisting of elements of order $p^j$.
Let $\varphi$ be the canonical epimorphism from $H_j$ to $H_j/H_{j-1}$.
We assert that for every nonzero homomorphism $\lambda:H_j/H_{j-1}\to C_p$ we have
\begin{equation}\label{eq:constant}
 \{\lambda(\varphi(g)):g\mid S_{j,i}\}=\{b\}
 \quad\text{for some } i\in[1,r_j]\text{ and }b\in C_p\setminus\{0\}.
\end{equation}
Indeed, for a nonprincipal character $\psi$ of $C_p$ the character $\psi\circ\lambda\circ\varphi$ of $H_j$ is nonprincipal and trivial on $H_{j-1}$.
Since equality holds in \eqref{eq:product} for $T_j$ over $H_j$, by Lemma~\ref{lem:equality} the character $\psi\circ\lambda\circ\varphi$ is constant and different from $1$ on some factor of $T_j$.
Since $\psi\circ\lambda\circ\varphi$ is trivial on $H_{j-1}$, the factor must be one of the $S_{j,i}$.
Since $\psi$ is injective, \eqref{eq:constant} follows.

For each $i\in[1,r_j]$ let $g_i'\mid S_{j,i}$ and let $e_{j,i}=\varphi(g_i')$.
By \eqref{eq:constant} no nonzero $\lambda$ vanishes on all the $e_{j,i}$, so they form a basis of $H_j/H_{j-1}$.
Let $\lambda_i$ be the $i$th coordinate with respect to this basis.
Since $\lambda_i(e_{j,k})=0$ for $k\ne i$, only $S_{j,i}$ can satisfy \eqref{eq:constant} for $\lambda_i$.
Thus $\lambda_i(\varphi(g))=1$ for every $g\mid S_{j,i}$.

For $i\ne k$ draw an edge $i\to k$ if $\lambda_k(\varphi(g))\ne0$ for some $g\mid S_{j,i}$.
Suppose that there is a directed cycle and let $J$ be the vertex set of a shortest one.
For each $i\in J$ the only edge from $i$ into $J$ leads to its successor $k$, since any other such edge would yield a shorter cycle.
Let $\lambda=\sum_{i\in J}\lambda_i$.
For $i\notin J$ we have $\lambda(e_{j,i})=0$.
For $i\in J$ with successor $k$ we have $\lambda(e_{j,i})=1$ but $\lambda(\varphi(g))=1+\lambda_k(\varphi(g))\ne1$ for some $g\mid S_{j,i}$, contrary to \eqref{eq:constant}.
Thus there is no directed cycle.
There is a vertex with no outgoing edge, since otherwise we could follow the edges until reaching a vertex for the second time.
Numbering such a vertex first and repeating the argument after its removal, we obtain an ordering in which every edge points to a smaller index.
Relabeling the factors and the basis in this order we obtain (2).

Conversely, suppose that (1) and (2) hold.
Then $k(S)=\sum_{j=1}^a r_j/p^{j-1}=K_1^*(G)$.
Let $T\mid S$ be minimal zero-sum and let $(j,i)$ be the largest pair in lexicographic order with $I_T\cap I_{S_{j,i}}\ne\varnothing$.
By the choice of $(j,i)$ all elements of $T$ belong to $H_j$ and those of order less than $p^j$ belong to $H_{j-1}$.
In $H_j/H_{j-1}$ the elements of $S_{j,k}$ with $k<i$ have $i$th coordinate zero by (2), whereas those of $S_{j,i}$ have $i$th coordinate $1$.
Since $\sigma(T)=0$, we obtain $p\mid |I_T\cap I_{S_{j,i}}|$.
Hence $S_{j,i}\mid T$ by (1) and $T=S_{j,i}$ by minimality.
This proves uniqueness.
\end{proof}

For the proofs of Theorem~\ref{thm:small} and Corollary~\ref{cor:extension} we need the following results due to Gao and Wang and to Kriz.

\begin{lemma}\label{lem:Kriz}
For every finite abelian group $G$ with $|G|>1$ we have $K_1(G)\ge K_1^*(G)$ by \cite[Proposition~3(2)]{GW}.
Let $p,q$ be distinct primes and let $m,n\ge1$.
For every prime $u$ we have $K_1(C_{u^m})=\sum_{j=0}^{m-1}u^{-j}$ \cite[Theorem~2]{GW}.
Moreover, by \cite[Theorem~6]{Kriz},
\begin{align*}
 K_1(C_{p^m}\oplus C_p^n)&\le K_1(C_{p^m})+K_1(C_p^{n+1})-1,\\
 K_1(C_{q^m}\oplus C_p^n)&\le K_1(C_{q^m})+K_1(C_p^n).
\end{align*}
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:small}]
Every minimal zero-sum sequence over $G\setminus\{0\}$ has length at least $2$.
If the length is odd, then it is at least $3$.
It follows from Proposition~\ref{prop:remove} that $K_1(G)\le K_1^*(G)$ for $p=2,3$.
This together with Lemma~\ref{lem:Kriz} implies $K_1(G)=K_1^*(G)$.

Suppose that $S$ has a unique factorization and $k(S)=K_1(G)$.
By Proposition~\ref{prop:structure} the factors can be indexed as $S_{j,i}$ with $|S_{j,i}|=p$ and $\ord(g)=p^j$ for every $g\mid S_{j,i}$.
Let $j\in[1,a]$ and for every $i\in[1,r_j]$ choose an arbitrary element $g_i$ from $S_{j,i}$.
With respect to the basis $e_{j,1},\cdots,e_{j,r_j}$ in (2) of Proposition~\ref{prop:structure} the matrix with columns $g_i+H_{j-1}$ is upper triangular with diagonal entries $1$.
Thus $g_1+H_{j-1},\cdots,g_{r_j}+H_{j-1}$ form a basis of $H_j/H_{j-1}$.

Conversely, suppose that (1) and (2) of Theorem~\ref{thm:small} hold.
Then $k(S)=\sum_{j=1}^a r_j/p^{j-1}=K_1(G)$.
Let $T$ be a minimal zero-sum subsequence of $S$.
Assume to the contrary that $T\ne S_i$ for every $i\in[1,l]$.
Let $p^j$ be the maximal order of an element of $T$ and let $J$ be the set of all $i$ such that $I_T\cap I_{S_i}\ne\varnothing$ and all elements of $S_i$ have order $p^j$.
By (1) we have $J\ne\varnothing$.
For each $i\in J$ let $T_i$ be the subsequence with index set $I_T\cap I_{S_i}$.
By the minimality of $T$ we have $1\le |T_i|<|S_i|=p$.
Since $p=2$ or $3$, either $|T_i|=1$ or $|S_iT_i^{-1}|=1$, whence $\sigma(T_i)=\varepsilon_i g_i$ for some $g_i\mid S_i$ and $\varepsilon_i\in\{1,-1\}$.
Since all elements of smaller order belong to $H_{j-1}$, it follows from $\sigma(T)=0$ that
\[
 \sum_{i\in J}\varepsilon_i(g_i+H_{j-1})=0.
\]
But by (2) of Theorem~\ref{thm:small} the elements $g_i+H_{j-1}$ with $i\in J$ form part of a basis of $H_j/H_{j-1}$, a contradiction.
Hence $S$ has a unique factorization, and $|S|=p\sum_{j=1}^a r_j=p\sum_{i=1}^r a_i$.
\end{proof}

For example, if $e_1,e_2$ form a basis of $C_3^2$, then $e_1^3\cdot e_2(e_2+e_1)(e_2-e_1)$ has a unique factorization and cross number $2$ by Theorem~\ref{thm:small}.
The basis condition in Theorem~\ref{thm:small} no longer suffices for $p=5$.
For a basis $e_1,e_2$ of $C_5^2$ let $S_1=e_1^3(e_1+e_2)(e_1-e_2)$ and $S_2=e_2^3(e_2+2e_1)(e_2-2e_1)$.
We have $\sigma(S_1)=\sigma(S_2)=0$.
Both sequences are minimal since the first component of each element of $S_1$ and the second component of each element of $S_2$ are $1$.
The determinant of any pair of representatives, one from each factor, is $1-uv\ne0$ for $u\in\{0,\pm1\}$ and $v\in\{0,\pm2\}$.
However, $e_1(e_1-e_2)(e_2-2e_1)$ is a zero-sum subsequence of $S_1S_2$, so the factorization is not unique.

\begin{corollary}\label{cor:extension}
Let $(p,r)$ satisfy the hypotheses of Theorem~\ref{thm:elementary} and let $m\ge1$.
Then $K_1(G)=K_1^*(G)$ for
\[
 G=C_{p^m}\oplus C_p^{r-1}\quad\text{and}\quad
 G=C_{q^m}\oplus C_p^r\quad\text{for every prime }q\ne p.
\]
\end{corollary}
\begin{proof}
For $r=1$ the assertion for $C_{p^m}$ follows from Lemma~\ref{lem:Kriz}.
For $r\ge2$ it follows from Lemma~\ref{lem:Kriz} with $n=r-1$ and Theorem~\ref{thm:elementary} that $K_1(C_{p^m}\oplus C_p^{r-1})\le K_1(C_{p^m})+r-1$.
Similarly, for $q\ne p$ we obtain $K_1(C_{q^m}\oplus C_p^r)\le K_1(C_{q^m})+r$ by Lemma~\ref{lem:Kriz} with $n=r$ and Theorem~\ref{thm:elementary}.
By the formula for cyclic groups of prime power order in Lemma~\ref{lem:Kriz}, both upper bounds equal $K_1^*(G)$.
The reverse inequalities follow from Lemma~\ref{lem:Kriz}.
\end{proof}

Let $p\ge5$ be a prime and let $S$ be a unique factorization zero-sum sequence over $C_p^r\setminus\{0\}$.
Let $S=S_1\cdots S_l$ be the irreducible factorization of $S$.
If $|S|>rp$, then $k(S)=|S|/p>r=K_1^*(C_p^r)$, so Proposition~\ref{prop:remove} implies that some $S_i$ has odd length less than $p$.
The condition $|S|>rp$ also forces $|S_j|>p$ for some $j$.
Indeed, for $2\le n\le p$ we have $n\ge p^{n/p}$, since $\log x/x$ is increasing on $[2,\exp(1)]$ and decreasing on $[\exp(1),\infty)$, and $\log 2/2>\log 5/5$.
Thus if $|S_i|\le p$ for all $i$, then $p^{|S|/p}\le\prod_{i=1}^l|S_i|\le p^r$ by \eqref{eq:product}, whence $|S|\le rp$.
This explains why He \cite[Section~5]{He} considered splitting factors of length greater than $p$.

Let $V$ be a subsequence of $T$.
We say that $\sigma(V)$ has a unique representation in $T$ if $I_W=I_V$ for every subsequence $W$ of $T$ with $\sigma(W)=\sigma(V)$.
For a subgroup $H$ of $G$ let $T_H$ denote the subsequence of $T$ consisting of all the elements of $T$ belonging to $H$.
For a nonempty zero-sum free sequence $T$ over $C_p^r$, the splitting argument of He \cite[Section~5]{He} leads to the following versions of \cite[Conjectures~22 and~23]{He}.
\begin{enumerate}
\item There exists $V\mid T$ with $1\le |V|<p$ such that $\sigma(V)$ has a unique representation in $T$.
\item There exists a cyclic subgroup $H$ with $T_H\ne1$ and $H\cap\Sigma_0(TT_H^{-1})=\{0\}$.
\end{enumerate}
In \cite[Section~1]{He} the set $\Sigma(T)$ includes the empty sum.
For the splitting in (1) we require $V\ne1$, since $0$ always has a unique representation in a zero-sum free sequence.
In (2) we exclude only nonempty subsequences of $TT_H^{-1}$ with sum in $H$, since $0\in\Sigma_0(TT_H^{-1})$.
Proposition~\ref{prop:ranktwo} disproves (1) since $2p-2\ge p$.
It also disproves (2), which implies (1).
Indeed, $1\le |T_H|\le p-1$ since $T_H$ is zero-sum free in a group of order $p$, and the partial sums including $0$ must be distinct.
If $W\mid T$ and $\sigma(W)=\sigma(T_H)$, then $\sigma(WW_H^{-1})\in H$.
The intersection condition and zero-sum freeness imply $W=W_H$, and $\sigma(T_HW^{-1})=0$ implies $W=T_H$.

\begin{proposition}\label{prop:ranktwo}
For each prime $p\ge5$ there exists a zero-sum free sequence $T$ of length $2p-2$ over $C_p^2$ such that only the empty subsequence and $T$ have sums with a unique representation in $T$.
\end{proposition}
\begin{proof}
Let $p=2h+1$ and let $b,c$ be a basis of $C_p^2$.
Let $a=b+2c$ and $T=a^{h+1}b^hc^{p-2}$.
If $a^xb^yc^z\mid T$ has sum zero, then $x+y\equiv2x+z\equiv0\pmod p$.
Since $0\le x+y\le p$, either $x=y=0$ or $x=h+1$ and $y=h$.
The latter implies $1+z\equiv0\pmod p$, contrary to $0\le z\le p-2$.
The former forces $z=0$.
Thus $T$ is zero-sum free.

Let $V$ be a nonempty proper subsequence of $T$.
If $0<v_g(V)<v_g(T)$ for some $g\mid T$, then by interchanging two indices of $g$, one in $V$ and one in $TV^{-1}$, we obtain a subsequence $W$ of $T$ with $\sigma(W)=\sigma(V)$ and $I_W\ne I_V$.
So we may assume that $v_g(V)=0$ or $v_g(V)=v_g(T)$ for every $g\mid T$.
We assign a minus sign to $g$ if $g\mid V$ and a plus sign otherwise.
Since $1\le |V|<|T|$, both signs occur.
It suffices to find nonzero integers $x,y,z$ with the signs assigned to $a,b,c$ such that $xa+yb+zc=0$, $|x|\le h+1$, $|y|\le h$ and $|z|\le p-2$.
Indeed, $a^{v_a(V)+x}b^{v_b(V)+y}c^{v_c(V)+z}$ is then another subsequence of $T$ with sum $\sigma(V)$.
The triples
\[
 (1,-1,-2),\qquad(h,-h,1),\qquad(h+1,h,-1)
\]
and their negatives satisfy the relation and account for all six sign patterns.
Finally, $0$ and $\sigma(T)$ have unique representations since $T$ is zero-sum free.
\end{proof}

Let $U$ be a minimal zero-sum sequence with $|U|>p$.
In the splitting argument of He one first needs an element $g\mid U$ such that $T=Ug^{-1}$ satisfies (1).
If such a $g$ exists, let $W\mid T$ with $1\le|W|<p$ such that $\sigma(W)$ has a unique representation in $T$.
Clearly $|W|<p\le |T|$.
One then replaces $U=T\cdot(-\sigma(T))$ by
\[
 W\cdot(-\sigma(W))\quad\text{and}\quad TW^{-1}\cdot(-\sigma(TW^{-1})).
\]
Both sequences are minimal zero-sum since $T$ is zero-sum free.
The first has length at most $p$, and the second has length at most $p$ if and only if $|TW^{-1}|<p$.
We shall show that (1) may fail for every $g\mid U$.

\begin{theorem}\label{thm:allpositions}
For every prime $p\ge5$ there exists a minimal zero-sum sequence $U$ of length $3(p-1)$ over $C_p^3$ such that for every $g\mid U$ and every nonempty proper $V\mid Ug^{-1}$, the sum $\sigma(V)$ has at least two representations in $Ug^{-1}$.
\end{theorem}
\begin{proof}
Let $p=2h+1$ and let $e_1,e_2,e_3$ be a basis of $C_p^3$.
For $\{i,j,k\}=\{1,2,3\}$ let $a_i=e_i+(h+1)(e_j+e_k)$ and let $U=\prod_{i=1}^3(a_i\cdot e_i^{p-2})$.
We first show that $U$ is a minimal zero-sum sequence.
Since $2(h+1)\equiv1\pmod p$, we have $\sum_{i=1}^3a_i=2\sum_{i=1}^3e_i$ and $\sigma(U)=0$.
Let $V$ be a zero-sum subsequence of $U$.
If $a_i$ is the only one of $a_1,a_2,a_3$ in $V$, then $v_{e_i}(V)\equiv-1\pmod p$, contrary to $v_{e_i}(V)\le p-2$.
If $a_ia_j\mid V$ and $a_k\nmid V$, then $v_{e_k}(V)\equiv-2(h+1)\equiv-1\pmod p$, also a contradiction.
If $a_1a_2a_3\mid V$, then $v_{e_i}(V)=p-2$ for every $i\in[1,3]$ and hence $V=U$.
Otherwise none of $a_1,a_2,a_3$ belongs to $V$ and $V=1$.
Therefore, $U$ is a minimal zero-sum sequence.

Let $g\mid U$, $T=Ug^{-1}$ and let $V$ be a nonempty proper subsequence of $T$.
If $0<v_x(V)<v_x(T)$ for some $x\mid T$, then by interchanging two indices of $x$ as in the proof of Proposition~\ref{prop:ranktwo} we obtain another representation of $\sigma(V)$.
So we may assume that $v_x(V)=0$ or $v_x(V)=v_x(T)$ for every $x\mid T$.
We assign a plus sign to $x$ in the first case and a minus sign in the second.
Since $1\le |V|<|T|$, both signs occur.
It suffices to find integers $c_x$, not all zero, for $x\in C_p^3$ with $v_x(T)>0$ such that
\[
 \sum_{x:\,v_x(T)>0}c_x x=0,\qquad |c_x|\le v_x(T)
\]
and each nonzero $c_x$ has the sign assigned to $x$.
Indeed, since $0\le v_x(V)+c_x\le v_x(T)$, there exists $W\mid T$ with $v_x(W)=v_x(V)+c_x$ for every such $x$.
Thus $W\ne V$ and $\sigma(W)=\sigma(V)$.
Multiplying a relation by $-1$, we may reverse all the signs.
For distinct $i,j,k$ we have
\begin{align}
 a_i-e_i+u e_j+v e_k&=0\quad (u,v\in\{h,-h-1\}),\label{eq:one}\\
 a_i-a_j+u e_i-v e_j&=0\quad (u,v\in\{h,-h-1\}),\label{eq:two}\\
 a_i+a_j+(h-1)(e_i+e_j)-e_k&=0.\label{eq:three}
\end{align}
These equalities follow from the definition of $a_i$ and $h\equiv-h-1\pmod p$.
In \eqref{eq:one} and \eqref{eq:two} the signs of $u$ and $v$ can be chosen independently.

After relabeling we may assume that $g=a_3$ or $g=e_3$.
Clearly, $v_{e_1}(T)=v_{e_2}(T)=p-2\ge h+1$.
Also $v_{e_3}(T)=p-2$ if $g=a_3$ and $v_{e_3}(T)=p-3\ge h$ if $g=e_3$.
Let $i=1$ if $g=a_3$ and $i=3$ if $g=e_3$.
Reversing all the signs if necessary, we may assume that $a_i$ is positive.
If $g=e_3$ and $e_3$ is negative, then \eqref{eq:one} with $i=3$ suffices since only one $e_3$ is needed.
Thus we may assume that $e_3$ is positive if $g=e_3$.
If some $a_j\mid T$ is negative, then in \eqref{eq:two} we may choose $u$ and $-v$ with the signs of $e_i$ and $e_j$, where $u=h$ for $g=e_3$.

So we may assume that every $a_j\mid T$ is positive.
If $e_j$ is negative for some $j$ with $a_j\mid T$, then \eqref{eq:one} with $a_j-e_j$ has the required signs for suitable $u,v$.
Indeed, if $g=e_3$, then $j\ne3$ and we may use $he_3$ since $e_3$ is positive.
It remains to consider the case in which $e_j$ is positive for every $j$ with $a_j\mid T$.
Since both signs occur, we have $g=a_3$ and only $e_3$ is negative.
Now \eqref{eq:three} with $k=3$ proves the assertion.
\end{proof}

Even if $\sigma(W)$ has a unique representation in $T$, splitting $U=T\cdot(-\sigma(T))$ may destroy the uniqueness of the factorization of the whole sequence.
Let $a,b$ be a basis of $C_p^2$, where $p\ge5$, and let
\[
 T=a^2 b^{p-2},\qquad U=T\cdot(-\sigma(T)),\qquad V=(a-b)\cdot(b-a).
\]
Since $T$ is zero-sum free, $U$ is minimal zero-sum.
We have $\Sigma_0(U)=\Sigma_0(T)\cup(-\Sigma_0(T))$ and neither $a-b$ nor $b-a$ belongs to this set, since $\Sigma_0(T)=\{ia+jb:0\le i\le2,\ 0\le j\le p-2\}$.
Hence $UV$ has a unique factorization.
For $W=a^2$ both $\sigma(W)$ and $\sigma(TW^{-1})$ have unique representations in $T$.
However, replacing $U$ by the two minimal zero-sum sequences $a^2\cdot(-2a)$ and $b^{p-2}\cdot(2b)$ destroys uniqueness.
Indeed, $a\cdot b^{p-3}\cdot(2b)\cdot(b-a)$ is a zero-sum subsequence of the resulting sequence and is not a product of any of the three factors.

\section{An Application to Holomorphic Eta Quotients}\label{sec:eta}

Let $N>1$ be an integer and let $\mathcal D_N$ denote the set of positive divisors of $N$.
By $H_N$ we denote the set of all eta quotients $f_x$ holomorphic on $\Gamma_0(N)$, where
\[
 f_x(z)=\prod_{t\mid N}\eta(tz)^{x_t},\qquad x\in\mathbb Z^{\mathcal D_N},
\]
and $\eta$ is the Dedekind eta function.
We call $\operatorname{wt}(f_x)=\frac12\sum_{t\mid N}x_t$ the weight of $f_x$.
Let $y=A_Nx$, where $A_N$ is the cusp order matrix and $y_t$ is $24$ times the order of $f_x$ at a cusp of denominator $t$.
Let $g_t$ be the class of the standard basis vector $e_t$ in $G_N=\mathbb Z^{\mathcal D_N}/A_N\mathbb Z^{\mathcal D_N}$, and let $m_t=\ord(g_t)$.
We recall the following results of Gu and Yang \cite[Theorems~2.1 and~2.3, Proposition~2.4, (2.1) and (2.4)]{GY}.

\begin{lemma}\label{lem:cusp}
The map $f_x\mapsto S_y=\prod_{t\mid N}g_t^{y_t}$ identifies $H_N$ with the zero-sum sequences on the classes $g_t$ labelled by $t$, with multiplicity $y_t$ at each label.
Products correspond to concatenations and irreducible factors to minimal zero-sum subsequences.
For every $t\mid N$ we have $m_t>1$, and for $f_x\in H_N$ we have
\[
 2\operatorname{wt}(f_x)=\varphi(\operatorname{rad}N)
 \sum_{t\mid N}\varphi(\operatorname{rad}\gcd(t,N/t))\frac{y_t}{m_t},
\]
where $\varphi$ is Euler's totient function and $\operatorname{rad}N$ is the product of the distinct prime divisors of $N$.

For $N=p^n$ with $p$ prime and $n\ge1$, we index the divisors $p^i$ by $i\in[0,n]$ and let $K=p^2-1$ and $m=Kp^{n-1}$.
Then $A_N(i,j)=p^{\max(i,n-i)-|i-j|}$, $m_0=m_n=m$, $m_i=Kp^{\max(i,n-i)}$ for $0<i<n$, and $G_N\cong C_K\oplus\bigoplus_{i=1}^{n-1}C_{m_i}$.
If $n\ge2$ and $y=A_Nx$, then $y_1\equiv y_0-Kp^{n-2}y_n\pmod m$.
If $y_0=y_n=0$, then $m_i\mid y_i$ for every $0<i<n$.
\end{lemma}

Different divisors of $N$ may correspond to the same element of $G_N$ \cite[Section~2]{GY}.
For example, for $N=2$ we have $2g_0+g_1=0$ and $\ord(g_0)=3$, whence $g_0=g_1$.
Thus $(3,0)$ and $(0,3)$ correspond to different eta quotients but to the same sequence over $G_2$ if the labels are disregarded.

We now assign distinct indices to all elements of $S_y$, even those with the same label.
Then $S_y$ has a unique factorization if and only if $f_x$ factors uniquely in $H_N$ and the cusp order vectors of its irreducible factors, counted with multiplicity, have pairwise disjoint supports.
Indeed, by Lemma~\ref{lem:cusp} each irreducible factorization of $f_x$ induces one of $S_y$ by distributing the indices of each label according to the multiplicities in the factors.
Conversely, disregarding the indices and retaining the labels we recover the factorization of $f_x$.
If the supports are pairwise disjoint, all indices of each label belong to one factor, so the distribution is unique.
Otherwise we may interchange two indices of the same label belonging to different factors.
Since each factor has length at least two, we obtain another irreducible factorization of $S_y$.
Thus if $S_y$ has a unique factorization, then for each $t\mid N$ every zero-sum subsequence of $S_y$ contains either all or none of the $y_t$ elements labelled by $t$.
In particular, $y_t\le m_t$ since $g_t^{m_t}$ is zero-sum.

Let $N=p^n$ as in Lemma~\ref{lem:cusp}.
For $n=1$, $\eta(z)^p/\eta(pz)$ has $y=(K,0)$, so its positive powers factor uniquely in $H_p$ and have arbitrarily large weights.
Let $G_0(N)=\{g_0,\cdots,g_n\}$ and let $K_1(G_0(N))$ denote the maximal cross number of a unique factorization zero-sum sequence over $G_0(N)$.

\begin{proposition}\label{prop:eta}
For $N=p^n$ we have
\[
 K_1(G_0(N))=\max\{1,n-1\},\qquad
 \max\operatorname{wt}(f_x)=\tfrac12\max\{p-1,(n-1)(p-1)^2\},
\]
where the maximum is taken over all $f_x\in H_N$ for which $S_y$ is a unique factorization zero-sum sequence.
For $n\ge2$ the maximum weight is attained by
\[
 \prod_{i=1}^{n-1}\frac{\eta(p^iz)^{p^2+1}}{\eta(p^{i-1}z)^p\eta(p^{i+1}z)^p},
\]
and for $n\ge2$ and odd $p$ this is the only such eta quotient of maximum weight.
\end{proposition}
\begin{proof}
Let $S$ be a nonempty unique factorization zero-sum sequence over $G_0(N)$.
For each index of $S$ let $i\in[0,n]$ be a label such that the element at this index equals $g_i$.
Let $y_i$ be the number of indices with label $i$.
This does not change the sum of any subsequence, so $S_y$ with these indices has a unique factorization and $k(S_y)=k(S)$.
By Lemma~\ref{lem:cusp} there is a unique $f_x\in H_N$ with $A_Nx=y$.
We first consider the case $n=1$.
Since there are only two labels, $S_y$ has at most two factors.
If there are two, they must be $g_0^K$ and $g_1^K$.
But $pg_0+g_1=0$ by the first column of $A_N$ and $p<K$, contrary to uniqueness.
Therefore, $S_y$ is a minimal zero-sum sequence.
Since the partial sums of lengths $0,\cdots,|S_y|-1$ are distinct, we have $|S_y|\le |G_N|=K$.
Now the result follows from $2\operatorname{wt}(f_x)=(p-1)k(S_y)$ and the fact that $g_0^K$ is a minimal zero-sum sequence with cross number $1$.

Let now $n\ge2$ and let $d=m/p$.
By Lemma~\ref{lem:cusp} every zero-sum subsequence of $\prod_{i=1}^{n-1}g_i^{m_i}$ has each multiplicity divisible by the corresponding order.
Thus this sequence has a unique factorization and cross number $n-1$.
Since $A_N(pe_1-e_2)=d(e_0+e_1)$ and reversing the indices preserves $A_N$, we have $d(g_0+g_1)=d(g_{n-1}+g_n)=0$.

Suppose first that $n=2$.
Then $m_0=m_1=m_2=m$.
By Lemma~\ref{lem:cusp} and reversal, $y_i=a_id+r$ for $0\le i\le2$ with $0\le r<d$.
If $r\ge p$, then $A_Ne_1=(p,p,p)^{\mathsf T}\le y$.
Since the corresponding zero-sum subsequence contains elements with all three labels, we have $y=A_Ne_1$ and $|S_y|=3p\le m$.

Let $0\le r<p$.
For $i\in[0,2]$ choose $a_i$ disjoint subsequences $g_i^d$ of the $y_i$ elements labelled by $i$.
Their sums, indexed by these subsequences, form a sequence $T=(dg_0)^{a_0}(dg_1)^{a_1}(dg_2)^{a_2}$ over $\langle dg_0\rangle\cong C_p$ since $dg_0=-dg_1=dg_2$.
If $0<r<p$, then a nonempty zero-sum subsequence of $T$ would yield a zero-sum subsequence of $S_y$ containing some but not all of the $y_i$ elements for some label $i$.
Therefore, $T$ is zero-sum free and $|T|\le p-1$ since the partial sums including $0$ are distinct.
It follows that $|S_y|=d|T|+3r\le(p-1)(d+3)\le m$, since $m-(p-1)(d+3)=(p-1)(p-2)$.
If $r=0$, then every zero-sum subsequence of $S_y$ contains either all or none of the $a_i$ subsequences $g_i^d$ for each $i$.
Thus the zero-sum subsequences of $S_y$ correspond one-to-one to those of $T$, and this correspondence preserves inclusion.
Hence $T$ has a unique factorization and $|S_y|=d|T|\le dpK_1(C_p)=m$ by Lemma~\ref{lem:Kriz}.
Thus $k(S_y)=|S_y|/m\le1$ for $n=2$.

It remains to consider the case $n\ge3$.
Let $(b,c,t,s)=(y_0,y_1,y_{n-1},y_n)$.
If $b,c\ge d$, then the zero-sum subsequence $g_0^dg_1^d$ contains all $b$ elements labelled by $0$ and all $c$ elements labelled by $1$, whence $b=c=d$.
Since $b,c\le m$, we have $b+c<m+d$ also for $\min\{b,c\}<d$, and similarly $s+t<m+d$.
Since $m_0=m_1=m_{n-1}=m_n=m$ and $y_i\le m_i$ for $2\le i\le n-2$, we obtain $k(S_y)<n-1+2/p$.
For $p=2$ the bound follows since $k(S_y)=2\operatorname{wt}(f_x)$ is integral.

Let $p\ge3$.
Assume to the contrary that $k(S_y)>n-1$.
Then $b+c+s+t>2m$ and by reversal we may assume $b+c>m$.
By Lemma~\ref{lem:cusp} and reversal, $ds\equiv b-c\pmod m$ and $t\equiv s\pmod d$.
Since $b+c>m$ and $b,c\le m$, we have $r=\min\{b,c\}>0$.
If $r\ge d$, then $b+c=2d<m$, a contradiction.
Thus $d\mid b-c$ and $(p-2)d<m-2r<|b-c|<m=pd$ imply $|b-c|=(p-1)d$.
Hence $m<b+c=(p-1)d+2r$ and $r>d/2>p^{n-1}$.
Since $ds\equiv b-c\pmod{pd}$, $t\equiv s\pmod d$ and $p\mid d$, we have $s\equiv t\equiv\pm1\pmod p$.

For every $i\in[2,n-2]$ we have $k(S_y)-y_i/m_i<2+2/p+n-4$ since $b+c+s+t<2m+2d$ and $y_h\le m_h$ for $h\in[2,n-2]\setminus\{i\}$.
It follows that $y_i/m_i>1-2/p>1/K\ge A_N(i,j)/m_i$ for $j=0,1$.
By Lemma~\ref{lem:cusp} we have
\[
 \big(A_N(0,j),A_N(1,j),A_N(n-1,j),A_N(n,j)\big)
 =\begin{cases}
 (p^{n-1},p^{n-1},p,p)&\text{if }j=1,\\
 (p^n,p^{n-2},1,1)&\text{if }j=0.
 \end{cases}
\]
If $A_Ne_j\le y$ for $j=0$ or $1$, then the corresponding zero-sum subsequence of $S_y$ contains every label since all entries of $A_Ne_j$ are positive.
Thus $A_Ne_j=y$ by uniqueness.

If $\min\{s,t\}\ge p$, then $A_Ne_1\le y$ with strict inequality at index $0$ since $b,c>p^{n-1}$, a contradiction.
Hence $\min\{s,t\}\in\{1,p-1\}$.
If $\min\{s,t\}=1$, then $s+t\le(p-1)d+2$ since $s\equiv t\pmod d$ and $s,t\le pd$.
This together with $b+c=(p-1)d+2r\le(p+1)d-2$ contradicts $b+c+s+t>2m$.
Thus $\min\{s,t\}=p-1$ and $b-c=(p-1)d$ since $b-c\equiv ds\equiv-d\pmod{pd}$ and $p$ is odd.
Now $b>(p-1)d>p^n$, $c>p^{n-2}$ and $s,t\ge1$.
Hence $A_Ne_0\le y$ with strict inequality at index $0$, a contradiction.

Finally, it follows from Lemma~\ref{lem:cusp} that
\[
 2\operatorname{wt}(f_x)=(p-1)^2k(S_y)-(p-1)(p-2)\frac{y_0+y_n}{m}\le(n-1)(p-1)^2.
\]
Since $A_N((p^2+1)e_i-p(e_{i-1}+e_{i+1}))=m_ie_i$ for $0<i<n$, the stated eta quotient corresponds to $\prod_{i=1}^{n-1}g_i^{m_i}$ and attains the bound.
For odd $p$ equality forces $y_0=y_n=0$ and $y_i=m_i$ for $0<i<n$, determining $f_x$ uniquely by Lemma~\ref{lem:cusp}.
\end{proof}

For $n\ge2$ Proposition~\ref{prop:eta} and Lemma~\ref{lem:Kriz} yield $K_1(G_0(N))=n-1<n\le K_1^*(G_N)\le K_1(G_N)$ since $G_N$ has $n$ nontrivial cyclic summands by Lemma~\ref{lem:cusp}.

\section*{Acknowledgements}
This work was supported by the National Natural Science Foundation of China (Grant No. 12671389).

\section*{Declaration of generative AI and AI-assisted technologies}
The authors used a large language model during the preparation of this manuscript for assistance with mathematical exploration, checking arguments, organization and language editing.
The authors are responsible for the mathematical statements, proofs, references and final text.

\end{document}